\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[paperwidth=210mm,paperheight=297mm,left=24mm,right=24mm,top=23.5mm,bottom=24mm,headheight=15pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,tikz,microtype,fancyhdr}
\usepackage[unicode=true,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\definecolor{ink}{HTML}{000000}
\definecolor{sea}{HTML}{242424}
\definecolor{clay}{HTML}{666666}
\definecolor{slate}{HTML}{494949}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,
 pdftitle={When three blocks determine the asymptotic rank of a graph tensor},
 pdfauthor={Mack Grenfell},
 pdfsubject={Graph tensors, maximum cuts and Ptolemaic geometry},
 pdfkeywords={graph tensors, asymptotic rank, maximum cuts, CAT(0), Ptolemy inequality}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.2ex \@plus -1ex \@minus -.2ex}{1.7ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{sea}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.9ex \@plus -.8ex \@minus -.2ex}{1.2ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{sea}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{sea}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prp}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\one}{\mathbf 1}

\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\numberwithin{equation}{section}
\begin{document}
\color{ink}
\thispagestyle{plain}
\begingroup
\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries When three blocks determine the\\asymptotic rank of a graph tensor\par}
\vspace{5pt}
{\color{sea}\large Sharp thresholds and rigidity near a maximum cut\par}
\vspace{6pt}
{Mack Grenfell\hfill{\color{slate}\small 16 December 2026}\par}
\endgroup\vspace{10pt}
\noindent\begingroup\small\textbf{Abstract.}
Let $M$ be the maximum cut of a finite graph of total weight $W$
with nonnegative edge weights. Put $b=W-M>0$ and let $g$ be the
gap to the next smaller cut value, capped at $b$. Write $2H$ for the
largest total degree of vertices that can switch shores independently
in a maximum cut. We prove
\[
   W\ge\frac{b(b-H)}{g}+8192b
   \quad\Longrightarrow\quad
   A_\infty=L_3=M+\frac{H^2}{4(M-H)},
\]
where $A_\infty$ is the CAT$(0)$ relaxation and $L_3$ the three-block
bound. Every maximizing distance table uses at most three sites on
the nonisolated vertices. These conclusions hold even with mass tests
on just five labels. Under the stated spectral and rectangular matrix
multiplication hypotheses, the formula gives the asymptotic rank
exponent over every field.

The leading term is sharp, even on connected simple unweighted graphs.
Four-label tests can require a remainder of order $b\sqrt{b/g}$.
For $L_3$ alone we give a sharp comparison attained on four vertices.
When $H=0$ and $b/g\ge1024$, the exact uniform threshold is
$b^2/g+3b+g$ even for Ptolemaic pseudometrics with four-label tests.
Without a gap assumption the worst excess $A_\infty-L_3$ has order
$b^{5/2}/W^{3/2}$ as $b/W\to0$.\par\endgroup

\section{An exact formula from the optimal cuts}\label{sec:intro}

Flattening a graph tensor across a maximum cut gives a lower bound
on its asymptotic rank. Grouping the vertices into three blocks can
improve this bound. For a graph close to bipartite, which vertices
belong in the third block? We show that, past an explicit threshold,
one reads them off from the maximum cuts. They are vertices that can
switch sides independently. The proof determines every optimizer of
a geometric relaxation. The tensor consequence uses the external
results specified in Section~\ref{sec:tensor}.

\subsection{The geometric problem}

All graphs are finite, undirected and loopless, with nonnegative real weights. We count each edge once, combine parallel edges and omit zero-weight edges. Write
\[
 W=\sum_{ij}w_{ij}>0,\quad M=\max_{c:V\to\{0,1\}}\sum_{ij}w_{ij}\one_{\{c_i\ne c_j\}},
 \quad b=W-M,\quad d_i=\sum_j w_{ij}.
\]
The symbol $d_i$ denotes a weighted degree. We use $\rho_{ij}$ and later $d_{ij}$ for distances. When $b>0$ let $g$ be any number in $(0,b]$ such that every cut below $M$ has weight at most $M-g$. Write $g_{\max}$ for the largest such $g$.

A set $S$ is \emph{free} if some fixed coloring off $S$ makes every coloring of $S$ optimal. Put
\begin{equation}\label{eq:H}
                  H=\tfrac12\max_{S\text{ free}}\sum_{i\in S}d_i .
\end{equation}
The empty set is free. On a free set the mixed difference of the cut value at two bits vanishes, so no two members are adjacent. Each member has half its incident weight on each fixed shore. Thus $H\le b$. This is the free-set statistic of Wang, Cao, Li and Gao \cite[Theorem 34]{Wang}, here taken over all maximum cuts.

The largest gap $g_{\max}$ gives the weakest size conditions in
Theorems~\ref{thm:main} and~\ref{thm:fifth}. For $H<b$ the numerical
boundary $W_*$ in \eqref{eq:threeboundary} is minimized at
$g=\min\{g_{\max},\sqrt{b(b-H)}\}$.

For example, on $K_4$ with
weights $(3,6,3,1,2,1)$ in lexicographic edge order,
the optimal strings with first bit zero are $0011,0110,0111$.
Either the second or the fourth bit can be free, each of degree six.
Thus $(W,M,H,g_{\max})=(16,12,3,4)$. Taking $g=4$ gives $W_*=17$,
while $g=2$ gives $W_*=16$. The second alternative in
\eqref{eq:threeboundary} also covers this example at $g=4$.
For $H=b$ that alternative always applies.

For a symmetric pseudometric $\rho$ on the labels write
\[
 P(\rho)=\sum_{ij}w_{ij}\rho_{ij}, \qquad
 C_k(\rho)=2\max_{\substack{\mu\ge0,\ \sum_i\mu_i=1\\|\operatorname{supp}\mu|\le k}}
                                     \mu^\top\rho\mu .
\]
We allow $k=\infty$, meaning all probability vectors. In particular $C_2$ is the diameter. The factor 2 counts the ordered-pair convention in Zhou's inequality \cite[Lemma 3.2, p.~48]{Zhou}. For $k\in\{2,3,\ldots\}\cup\{\infty\}$ let
\begin{itemize}
\item $A_k$ be the supremum of $P(\rho)$ with $C_k(\rho)\le1$ over distances between labels in a CAT$(0)$ space,
\item $B_k$ be the corresponding maximum over pseudometrics satisfying Ptolemy's inequality
\[
             \rho_{ab}\rho_{ij}\le \rho_{ai}\rho_{bj}+\rho_{aj}\rho_{bi}
\]
on all quadruples.
\end{itemize}
In both problems different labels may coincide. We have $A_k\le B_k$ by CAT$(0)$ comparison \cite{FLS}, and $B_\infty$ is the Ptolemy--Zhou bound of \cite{Wang}. Every cut is admissible, so both bounds lie in $[M,W]$ and equal $W$ when $b=0$. The support bound restricts only the probability vectors. A single CAT$(0)$ realization must accommodate the entire table, and Ptolemy must hold on every quadruple in the second problem. Since the feasible sets shrink as $k$ increases, an upper bound and rigidity at $k$ extend to every larger support size when a full-budget table attains the bound.

\begin{thm}[Sharp leading threshold]\label{thm:main}
Suppose $b>0$ and either
\begin{equation}\label{eq:threshold}
                            W\ \ge\ b^2/g+2^{13} b,
\end{equation}
or
\begin{equation}\label{eq:mass-threshold}
          W\ \ge\ \max\left\{2^{13}b,\ \frac{b(b-H)}{g}+96b\sqrt{b/g}\right\}.
\end{equation}
Then
\begin{equation}\label{eq:value}
                 A_4=A_\infty=M+\frac{H^2}{4(M-H)} .
\end{equation}
Every maximizing table for either problem, restricted to the positive-degree labels, is obtained as follows. Take a free set attaining \eqref{eq:H} with its fixed shores. Put the two shores at $o,o'$ and the free set at $z$, with
\begin{equation}\label{eq:shape}
       t=\frac{H}{2(M-H)},\qquad
       \rho_{oo'}=1-t^2,\qquad \rho_{oz}=\rho_{o'z}=(1+t)/2 .
\end{equation}
For $H=0$ this means just a maximum cut. Conversely every such placement, extended to isolated labels by duplicating a site, attains \eqref{eq:value}. No coefficient below one on $b^2/g$ in \eqref{eq:threshold} works uniformly with any fixed linear remainder, even on connected simple graphs with unit weights and $H>0$. More precisely, for every fixed $0\le h<1$ the leading coefficient $1-h$ of $b^2/g$ in \eqref{eq:mass-threshold} is sharp along sequences with $b/g\to\infty$ and $H/b\to h$.
\end{thm}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\path[use as bounding box] (0,0) rectangle (446,109);
\foreach \a/\b in {1/1,2/3,3/2,3/1,2/2}
 \draw[slate!70,line width=.65pt] (46,{29*\a-10})--(170,{29*\b-10});
\foreach \y in {19,48,77}{
  \fill[sea] (46,\y) circle (3.3pt);
  \fill[sea] (170,\y) circle (3.3pt);}
\foreach \y/\z in {36/19,68/77}{
 \draw[clay,line width=1pt] (46,\z)--(108,\y)--(170,\z);
 \draw[draw=sea,fill=white,line width=1.15pt] (108,\y) circle (3.2pt);}
\node[above,sea] at (46,87) {$o$};
\node[above,clay] at (108,87) {$S$};
\node[above,sea] at (170,87) {$o'$};
\draw[->,slate] (204,48)--(231,48);
\draw[sea,line width=1.15pt] (260,25)--node[below=4pt,ink] {$M-H$}(416,25);
\draw[clay,line width=1pt] (260,25)--node[above left] {$H$}(338,81)--node[above right] {$H$}(416,25);
\fill[sea] (260,25) circle (3.5pt) (416,25) circle (3.5pt);
\draw[draw=sea,fill=white,line width=1.15pt] (338,81) circle (3.4pt);
\node[below left,sea] at (260,25) {$o$};
\node[below right,sea] at (416,25) {$o'$};
\node[above=3pt,sea] at (338,81) {$z$};
\end{tikzpicture}
\caption{The two fixed shores and a free set. Each vertex of $S$ (open circles) sees the two shores in equal weight. On the right the labels give total edge weights between groups. The metric distances are given by \eqref{eq:shape}.}\label{fig:free}
\end{figure}

For the lower bound, put the sites in the Euclidean plane. With mass $u$ on the third site the largest value of $2\mu^\top\rho\mu$ occurs with the other two masses equal and is
\begin{equation}\label{eq:three}
     (1-t^2)(1-u)^2+2(1+t)u(1-u)=1-(t-(1+t)u)^2 .
\end{equation}
The weight across the fixed shores is $M-H$ and the other two crossing weights are $H,H$. The score is
\begin{equation}\label{eq:profile}
        (M-H)(1-t^2)+H(1+t)=M+Ht-(M-H)t^2 .
\end{equation}
Maximizing gives \eqref{eq:shape} and \eqref{eq:value}. The work is to exclude more general placements. The coefficient $2^{13}$ in the linear term is chosen for transparent estimates. For $H=0$ we obtain the exact threshold $W\ge b^2/g+3b+g$ once $b/g\ge1024$, even for the four-point Ptolemy relaxation (Theorem~\ref{thm:isolatedexact}). For the four-label problem Proposition~\ref{prp:next} shows that the $b\sqrt{b/g}$ remainder in \eqref{eq:mass-threshold} is necessary in general. Testing one more label changes the answer. Theorem~\ref{thm:fifth} gives the same value and rigidity for $A_5$ and $A_\infty$ when
\[
             W\ge b(b-H)/g+8192b .
\]
Its remainder has optimal order even along sequences with $H/b\to1$ and $H<b$. The proof matches pairs of vertices that cannot be simultaneously free, then tests each pair together with a third vertex and the two diameter endpoints. The optimal linear coefficient for $A_\infty$ when $0<H<b$ remains open.

\subsection{Application to tensor rank}\label{sec:tensor}

For each edge $ij$ take the tensor $\sum_{a=1}^{N_{ij}} e_a\otimes e_a$ between its endpoints, and group all incident factors at each vertex. Take $N_{ij}=2^{\floor{n w_{ij}}}$. Over a fixed field $K$ write $\Gamma_K$ for the limit of the base-two logarithm of the tensor rank divided by $n$. We follow \cite[Section 2.1, pp.~5--6]{Wang}. As in \cite[(2.6), p.~6]{Wang}, the three-block number $L_3$ is the maximum, over all maps of vertices to three groups, of
\begin{equation}\label{eq:U}
 U(x,y,z)=x+y+\frac{[(x+y)z-xy]_+^2}{4xyz}
 \qquad (x\ge y\ge z>0),
\end{equation}
where $x,y,z$ are the sorted crossing weights, $[a]_+=\max(a,0)$ and $U(x,y,0)=x+y$.

\para{External inputs.}
We use the three-block restriction and spectral representation of \cite[Lemma 1 and Proposition 3, pp.~7--8]{Wang}, including the CAT$(0)$ realization in the proof of Proposition 3. They give, over every field,
\begin{equation}\label{eq:inputs}
                 M\le L_3\le\Gamma_K\le A_\infty\le B_\infty.
\end{equation}
Grouping the factors and fixing the internal indices leaves a rectangular matrix multiplication tensor. The three logarithmic dimensions divided by $n$ tend to $x,y,z$ because rounding costs less than one bit per edge. Its rank is at least its asymptotic rank, so the all-fields identity in \cite{Rect} gives the lower bound by homogeneity and continuity of $U$. On the other side, spectral duality writes the exponent as a maximum of weighted sums of binary wire prices. Their zero-distance quotient embeds in a CAT$(0)$ space by \cite[Corollary 3.4 and Theorem 4.3]{Eucl}, and they satisfy the full quadratic budget \cite{ZhouOld,Zhou}. We take these preprint results as assumptions for the tensor applications.
The geometric comparison $L_3\le A_\infty$ also follows directly from
the triangle realization in Section~\ref{sec:threeboundary}. All statements
about $A_k,B_k$ are independent of the tensor inputs.

\begin{cor}\label{cor:tensor}
Assume $b>0$, the spectral and rectangular inputs above, and either \eqref{eq:mass-threshold} or \eqref{eq:fifth}. Then over every field,
\[
             \Gamma_K=L_3=M+\frac{H^2}{4(M-H)} .
\]
On the nonisolated labels, any maximizing wire table has the form \eqref{eq:shape}. In particular the formula holds eventually in every family of integer-weighted graphs with $W\to\infty$ and $\limsup b/\sqrt W<1$. For integer weights it suffices more generally that $b=o(W)$ and $\limsup b(b-H)/W<1$.
\end{cor}
\begin{proof}
For $H>0$ use $U(M-H,H,H)$, and for $H=0$ use a cut. Apply Theorem~\ref{thm:main} or~\ref{thm:fifth} and \eqref{eq:inputs}. In the integer case take $g=1$ whenever $b>0$. Bipartite graphs give $\Gamma_K=W$ directly.
\end{proof}

\para{Relation to earlier results.}
Wang, Cao, Li and Gao \cite[Theorem 34 and Corollary 35, pp.~35--37]{Wang} consider large weights on one edge or a fixed bipartite set of edges. They obtain the exact eventual value of $L_3$, the leading correction for $\Gamma_K$, and eventual equality with the maximum cut when $H=0$. Their formula for $H$ in the residual graph is exactly \eqref{eq:H} once all heavy edges are forced across the cut. The new assertions are exactness at positive $H$, a uniform threshold independent of a distinguished heavy edge, and rigidity of every maximizing table on nonisolated labels. For $L_3$ itself, Theorem~\ref{thm:threeboundary} gives the finer condition
\[
             W\ge b(b-H)/g+3b+g\qquad\text{or}\qquad b(b-H)\le g^2 .
\]
At the weight boundary an asymmetric partition can tie the free-set
partition. A graph on just four vertices realizes both partitions as
optimal full-budget tables.

\subsection{Bounds without a cut gap}
Even if $g$ is arbitrarily small, three blocks still capture the first correction to the cut. Theorem~\ref{thm:remainder} gives
\[
                   0\le A_\infty-L_3\le4096 b^{5/2}/W^{3/2}
\]
and constructs a fixed graph of varying weights on which the order is attained. We round the whole table to a random tree, then apply the tree inequality of \cite[Theorem 4]{Wang}. This upper bound therefore transfers to $\Gamma_K-L_3$ under \eqref{eq:inputs}. The lower example is a $29$-vertex graph. Here the semidefinite maximum cut bound also equals $L_3$. A separate lift gives connected simple unweighted examples. The underlying $27$-vertex Schläfli graph by itself disproves the proposed geometric comparison $A_\infty\le\mathrm{SDP}$ \cite[Section 10.2, p.~57]{Tomar}.

A six-point product of trees already separates the geometric bound from $L_3$ in \cite[Section 9.2, p.~40]{Wang}. Tomar \cite[Theorem 8.15, pp.~32--34]{Tomar} gives an unweighted seven-vertex example. Jiang \cite[Theorem 1, pp.~1--2]{Jiang} proves a strict gap even between the relaxation and the tensor exponent on a weighted six-vertex graph, with a product-of-tripods witness. Our results quantify the worst geometric error as $b/W\to0$ and separate it from the semidefinite bound in that regime. They do not settle either spectral question in \cite[Problems 8.1--8.2]{Zhou}.

How many labels should be tested at a time? For $k=h+2$ let the cut deficit tend to zero relative to $W$. Theorem~\ref{thm:finite} determines the largest possible limiting value of $W(A_k-A_\infty)/b^2$ by an approximation problem on the line. It is $1/[2(\exp(2)-1)]$ for triples, $0.02068705\ldots$ for four labels, and asymptotic to $1/(12h^2)$ as $h$ grows. The extremal examples require just one edge deletion to become bipartite. They separate restricted tests from full ones even for tree distances.

\para{Role of the hypotheses.} With Ptolemy in place of curvature, \eqref{eq:value} still follows at the larger threshold $2^{25}b^2/g$ by a separate argument verified in Lean. If $H=0$, the much smaller $b^2/g+16b$ suffices even there. When $g$ is small, the excess over the free-set value can be much larger. Appendix~\ref{sec:cat95} proves the sharp CAT$(0)$ bound $M+b^2/[4(W-2b)]$ for $M\ge19W/20$. The same numerical bound for the full Ptolemy problem was obtained in \cite[Theorem 23, p.~25]{Wang} with a fractional odd-cycle packing of weight $b$ and a length restriction on the packed cycles. Our result uses no packing and classifies equality. In particular, if $H=b$ then a maximizing free set gives weights $W-2b,b,b$ between the three groups. Hence \eqref{eq:value} holds already for $W\ge20b$ in this endpoint case. Section~\ref{sec:support} computes the larger sharp asymptotic constants for the Ptolemy relaxations. These results do not settle \cite[Conjecture 39, p.~39]{Wang} for arbitrary weights with two edge deletions.

\section{A cut distribution from a diameter}\label{sec:diameter}

The main difficulty in proving \eqref{eq:value} is that many vertices can be nearly indifferent between shores. Rounding them all to their more likely shore can discard the full correction term. We keep a distribution of cuts and compare two ways it can lose value. First it can produce a suboptimal cut. Second, the geometric distance on an edge can fall strictly below the estimate used in rounding. The second loss is what lets us distinguish vertices that can move \emph{together} in a maximum cut.

\subsection{Coordinates and an identity}

We drop isolated labels before choosing a diameter throughout Sections~\ref{sec:diameter}--\ref{sec:ptolemy}. Any feasible placement restricts to the remaining labels and extends back by duplicating a site. Suppose $P(\rho)\ge M$, $b>0$, and initially assume just the constraints of $B_4$. Take diameter endpoints $o,o'$ and set
\[
 D=\rho_{oo'}=1-t^2,\quad d=\rho/D,\quad \theta=t^2/D,\quad
 m=\frac{t}{2(1-t)},\qquad \lambda=b/W .
\]
Here $D\ge M/W>0$ and $0\le t\le\sqrt\lambda$. Define
\begin{equation}\label{eq:coord}
 d(o,i)=x_i+s_i,\quad d(o',i)=1-x_i+s_i,\quad
 r_i=\min(x_i,1-x_i),\quad a_i=x_i(1-x_i).
\end{equation}
The triangle inequalities and diameter give $0\le s_i\le r_i\le1/2$. For a probability vector $\nu$ on at most two labels let bars denote its means. Give these labels total mass $z\in[0,1/2]$ and give the anchors masses $1/2-(1-\bar x)z$ and $1/2-\bar x z$. Masses at repeated labels are added. Expansion of $2\mu^\top d\mu\le1+\theta$ gives
\begin{equation}\label{eq:joint}
 \bar s z-z^2\bigl(\bar s+\bar x(1-\bar x)-\tfrac12\nu^\top d\nu\bigr)
                          \le \theta/4 .
\end{equation}
With $C_k\le1$ the same calculation applies to any $\nu$ on at most $k-2$ labels. With one label use $z=s_i/[2(s_i+a_i)]$ when the denominator is positive. Then
\begin{equation}\label{eq:basic}
    s_i^2\le\theta(s_i+a_i)\le2\theta r_i,\quad
    s_i\le m,\qquad m^2=\theta(1/4+m).
\end{equation}
In fact $s_i^2\le\theta(s_i+1/4)$ and $m$ is the nonnegative root.

Write $Q(x,y)=x+y-2xy$ and $Q_{ij}=Q(x_i,x_j)$. The Ptolemy slack relative to the two anchors is
\[
 E_{ij}=Q_{ij}+s_i+s_j+2s_i s_j-d_{ij}\ge0 .
\]
If $t=0$, then $s_i=0$ and independent Bernoulli bits of parameters $x_i$ dominate all distances by their separation probabilities. Thus $P\le M$. Equality requires every assignment of positive probability to be optimal. The nondeterministic bits could then be varied independently, so they form a free set. If $H=0$, every bit is deterministic and every label coincides with an anchor by \eqref{eq:coord}. If $H>0$, the value in \eqref{eq:value} strictly exceeds $M$. This disposes of $t=0$ in the main theorem.

For $t<1/2$ put
\begin{equation}\label{eq:v}
 v_i=\frac{x_i-s_i}{1-2s_i},\quad r'_i=\min(v_i,1-v_i),\quad
 V_{ij}=Q(v_i,v_j),\quad U_{ij}=1-V_{ij}.
\end{equation}
Use mutually independent Bernoulli bits of parameters $v_i$. The crossing and uncut probabilities on an edge are $V_{ij}$ and $U_{ij}$. For distinct labels $i,j$, $U_{ij}\ge\max(r'_i,r'_j)$, and $r'_i\le r_i\le r'_i+s_i$. Substitution of $x_i=s_i+(1-2s_i)v_i$ gives the identity
\begin{equation}\label{eq:basicround}
 d_{ij}=V_{ij}+2(s_i+s_j)U_{ij}+4s_i s_j V_{ij}-E_{ij}.
\end{equation}
In particular the linear error is paid on uncut edges. Write
\[
 f=M-\sum w_{ij}V_{ij}\ge0,\qquad \sum w_{ij}U_{ij}=b+f .
\]

\begin{lem}\label{lem:rough}
If $\lambda\le 2^{-13}$, then $t\le3\lambda$ and $f+\sum w_{ij}E_{ij}\le3tb$.
\end{lem}
\begin{proof}
From \eqref{eq:basic}, $s_i\le r_i/2+\theta$, so $r_i\le2r'_i+2\theta$ and $s_i^2\le4\theta(r'_i+\theta)$. Thus $4s_i s_j\le16\theta(U_{ij}+\theta)$. Summing \eqref{eq:basicround} yields
\[
 \theta M+f+\sum w_{ij}E_{ij}\le(4m+16\theta)(b+f)+16\theta^2W
                              \le 2.4t(b+f).
\]
For the last inequality use $t\le1/90$ and $\theta W\le b/D$. Rearranging proves both claims.
\end{proof}

\subsection{The contribution of curvature}

Define the excess or shortfall in the estimate that retains only the larger $s$ on an uncut edge. Set
\begin{align}
 L_{ij}&=\max(s_i,s_j),\qquad J_{ij}=V_{ij}+2L_{ij}U_{ij}-d_{ij},\notag\\
 G_{ij}&=[J_{ij}]_+,\qquad N_{ij}=[-J_{ij}]_+,\qquad
 \Phi=f+\sum w_{ij}G_{ij}.                                      \label{eq:resid}
\end{align}
We use $Y=\sum w_{ij}U_{ij}L_{ij}$. The resulting score identity is
\begin{equation}\label{eq:score}
                P=D\left(M+2Y-\Phi+\sum w_{ij} N_{ij}\right).
\end{equation}
By \eqref{eq:basicround}, $0\le G_{ij}\le E_{ij}$.

\begin{lem}[Comparison on an edge]\label{lem:compare}
Suppose $\rho$ is realized in a CAT$(0)$ space. If $s_i\le\eta r_i$ and $s_j\le\eta r_j$ for $0\le\eta\le1/100$, then
\[
         N_{ij}=0,\qquad G_{ij}\ge(1-4\sqrt\eta)(Q_{ij}-|x_i-x_j|).
\]
The assertion $N_{ij}=0$ alone holds up to $\eta=1/12$.
\end{lem}
\begin{proof}
Put $h_i=s_i(1+s_i)$ and form the two Euclidean comparison triangles on the unit base $oo'$, one above and one below. Their tips have coordinates
\[
          X_i=x_i+(2x_i-1)s_i,\qquad |Y_i|=2\sqrt{a_i h_i}.
\]
Both projections belong to the base, since $s_i\le\min(x_i,1-x_i)$ and likewise for $j$. Compare to the point where the straight segment between the tips meets the base. The CAT$(0)$ inequalities in the two triangles and the triangle inequality give
\[
 d_{ij}^2\le C^2=(X_i-X_j)^2+(|Y_i|+|Y_j|)^2 .
\]
Writing $B=Q_{ij}+s_i+s_j+2s_i s_j$, direct expansion gives the useful square
\begin{equation}\label{eq:comp}
                 B^2-C^2=4\left(\sqrt{a_i a_j}-\sqrt{h_i h_j}\right)^2 .
\end{equation}
Let $Q=Q_{ij}$ and $l=|x_i-x_j|$. Then $Q^2-l^2=4a_i a_j$ and $Q\ge\max(r_i,r_j)$. For $0\le\eta\le1/12$ we have $h_i\le2.1\eta a_i$ and $B\le(1+2.1\eta)Q$. By \eqref{eq:comp},
\[
  C^2\le l^2+9\eta Q^2,\qquad C\le l+3\sqrt\eta\,Q.
\]
Dividing \eqref{eq:comp} by $B+C$ gives
\[
 E_{ij}\ge B-C\ge\frac{(1-2.1\eta)^2}{1+2.1\eta+3\sqrt\eta}(Q-l)
       \ge(1-3\sqrt\eta-6.3\eta)(Q-l).
\]
If $Q=0$ the conclusion is immediate.

By \eqref{eq:basicround} we must subtract $2\min(s_i,s_j)U_{ij}+4s_i s_j V_{ij}$ from $E_{ij}$ to get $J_{ij}$. Write $u=\min(r_i,r_j)$ and $v=\max(r_i,r_j)$. If the nearer endpoints are the same, $Q-l=2u(1-v)\ge u$. Otherwise $Q-l=2uv$ and $U_{ij}\le u+v$. Either choice is valid at ties. In both cases the subtraction is at most $(2\eta+2\eta^2)(Q-l)$. For $\sqrt\eta\le1/10$ this gives the stated bound on $G_{ij}$. For $\eta\le1/12$ use instead $B+C\le2(1+2.1\eta)Q$ in \eqref{eq:comp}. The resulting coefficient of $Q-l$ in the bound on $E_{ij}$ is at least
\[
       \frac{(1-2.1\eta)^2}{2(1+2.1\eta)}>2\eta+2\eta^2,
\]
which proves the remaining assertion.
\end{proof}

\subsection{Shared slack at the diameter}

Fix $t>0$ and set $s_*=\max_i s_i=mp$, $a=1-p$ and $e=m-s_*=ma$. We call a label \emph{regular} when $s_i\le r_i/100$. The next estimates control all other labels uniformly, even as $p$ approaches one.

\begin{lem}\label{lem:transfer}
Assume $\lambda\le2^{-13}$. Under the constraints of $B_4$, every label satisfies
\begin{equation}\label{eq:si}
             s_i\le4t r_i+2.1t\sqrt{a r_i}+4.1 t^2a .
\end{equation}
Each nonregular label has $s_i\le450te$. If in addition the table is realized in a CAT$(0)$ space, then
\begin{equation}\label{eq:neg}
                         \sum w_{ij}N_{ij}\le140 bte .
\end{equation}
\end{lem}
\begin{proof}
Let $k$ attain $s_*$. Give $k,i$ masses $z,w\ge0$, $z+w\le1/2$, with the remaining masses at the anchors as in \eqref{eq:joint}. Put $R_i=s_i+r_i$. Expansion and the triangle inequality give
\begin{equation}\label{eq:master}
 s_* z+s_i w-(1/4+m)z^2-R_i(2zw+w^2)\le\theta/4 .
\end{equation}
Indeed the coefficient at $k$ is at most $1/4+m$ and at $i$ at most $R_i$. Half the mixed coefficient is $(s_i+s_*+Q_{ik}-d_{ik})/2\le R_i$ by the reverse triangle inequality using the anchor nearer $i$. This argument permits $k=i$ because we add the masses before evaluating the test.

In \eqref{eq:master} take $z=s_*/[2(1/4+m)]=pt/(1+t)$. The remaining right side is $\theta(1-p^2)/4$. With $w=\tfrac12\sqrt{\theta(1-p^2)/R_i}$ when $0<w\le1/4$, this gives
\[
             s_i\le 2z R_i+\sqrt{\theta(1-p^2)R_i}.
\]
If the indicated $w$ is larger, using $w=1/4$ gives $s_i\le2zR_i+2\theta(1-p^2)$. A zero optimum is treated by a limit, and $R_i=0$ is trivial. Now $R_i\le2r_i$, $1-p^2\le2a$ and $t\le3\lambda$, proving \eqref{eq:si}.

For a nonregular label we use a different transfer. Give $k$ mass $z=t/(1+t)$ and both anchors mass $(1-z)/2$. In $2\mu^\top d\mu\le 1/D$ this leaves slack $4z(1-z)e$. Move any mass $\xi$ with $0<\xi\le1/8$ from the nearer anchor to $i$. Dividing the change by $4\xi$ and using the triangle inequality for the distance to $k$ gives
\[
        (1-2z-\xi)s_i\le(\xi+z)r_i+z(1-z)e/\xi .
\]
For $r_i<100s_i$ take $\xi=1/202$. Since $z\le3/8192$, this gives $s_i\le450te$. For $r_i<12s_i$ take $\xi=1/26$ to obtain $s_i\le54te$.

For \eqref{eq:neg} assume the extra curvature hypothesis. If $r_i\ge12s_i$ and $r_j\ge12s_j$, then $N_{ij}=0$ by Lemma~\ref{lem:compare}. If just $r_i<12s_i$, then $s_j\le r_j/12\le U_{ij}/11$. Equation \eqref{eq:basicround} gives $N_{ij}\le 128te U_{ij}$. If $r_i<12s_i$ and $r_j<12s_j$ use $N_{ij}\le108te U_{ij}+4(54te)^2$. Thus the left side of \eqref{eq:neg} is at most
\[
              128te(b+f)+4(54te)^2 W\le140 bte
\]
by Lemma~\ref{lem:rough}, $Wt\le3b$ and $e\le m\le0.51t$.
\end{proof}

\section{The sharp leading threshold}\label{sec:threshold}

Until Section~\ref{sec:fifth}, assume \eqref{eq:threshold} or \eqref{eq:mass-threshold} and take a CAT$(0)$ table with $C_4(\rho)\le1$, $t>0$ and $P$ at least the value \eqref{eq:value}. Use the notation of Section~\ref{sec:diameter}. The two parameters measuring the freedom in the graph and the loss in our rounding are
\[
                       h=H/b,\qquad q=\Phi/g .
\]
In particular $0\le h\le1$ and $\lambda\le2^{-13}$. Write $s=b/g\ge1$. Lemma~\ref{lem:rough} gives $0\le q\le3ts$, since $G_{ij}\le E_{ij}$ by \eqref{eq:basicround}.

The proof has two steps. First we bound heights near the anchors in
terms of the loss $\Phi$, allowing that loss to be arbitrarily small.
Then we control $Y$, the weighted sum of the larger heights on uncut
edges. Its leading contribution comes from a free set. The joint mass
test bounds the rest in terms of $\Phi/g$. Only in the final comparison
do we need the precise lower bound on $W$.

\subsection{Which vertices can be free?}

\begin{lem}\label{lem:free}
Any independent subset $I$ of $\{i:r'_i>q\}$ is free for some fixing of the complementary bits. Moreover
\begin{equation}\label{eq:load}
             \sum_{ij:\,\{i,j\}\cap I\ne\varnothing} w_{ij}U_{ij}\le H+f .
\end{equation}
For an edge $ij$ with $r'_i,r'_j>q$, one has $w_{ij}\ge g/2$ and
\begin{equation}\label{eq:corners}
    q\ge\min\{v_i v_j,(1-v_i)(1-v_j)\}+\tfrac12 G_{ij}.
\end{equation}
\end{lem}
\begin{proof}
Condition on all bits outside $I$. The cut value separates into a sum of one-variable terms. If $I$ is not free, then for each fixing either no completion is optimal or some bit takes the same value in all optimal completions. For nonempty $I$ the conditional loss is then at least $g\min_{i\in I}r'_i>f$, an impossibility. The empty case is immediate. For any cut we may optimize the bits of $I$ independently to leave at most half their incident weight uncut. This improvement costs at most the loss of the original cut. Taking expectations and using $\sum_{i\in I}d_i\le2H$ gives \eqref{eq:load}.

For the edge, condition on every bit except $i,j$. With at most two optimal corners of this square, the probability of a loss is at least $\min(r'_i,r'_j)$. An adjacent pair fixes a bit. For a diagonal, condition on the first bit and observe that at most one value of the second works. Thus some fixing has three optimal corners. Four are impossible since the mixed difference is $-2w_{ij}$. The missing corner has equal bits and loses $2w_{ij}\ge g$. Under every fixing the probability of a loss is at least the smaller probability of the two equal-bit corners. In particular
\[
      f/g\ge \min\{v_i v_j,(1-v_i)(1-v_j)\}.
\]
Adding just this edge's contribution $w_{ij}G_{ij}/g$ proves \eqref{eq:corners}.
\end{proof}

Suppose $s_i\le\eta r_i$ and $s_j\le\eta r_j$ with $\eta\le1/100$, and both $r'$ exceed $q$. Then \eqref{eq:corners} on a positive edge implies
\begin{equation}\label{eq:conflict}
                q\ge (1-4\sqrt\eta)\min(r_i,r_j).
\end{equation}
Indeed $(1-\eta)r_i\le r'_i\le r_i$. For the same nearer shore, the minimum in \eqref{eq:corners} is $r'_i r'_j$ and $G_{ij}/2$ is at least $(1-4\sqrt\eta)\min(r_i,r_j)(1-\max(r_i,r_j))$. For different shores the minimum is $\min(r'_i,r'_j)(1-\max(r'_i,r'_j))$ and $G_{ij}/2$ is at least $(1-4\sqrt\eta)r_i r_j$. Both conclusions follow from Lemma~\ref{lem:compare}.

\subsection{Uniform bounds for the anchor errors}

In particular the regular sites with $r_i>2q$ form an independent set, to which \eqref{eq:load} applies. On all remaining sites let $s_0$ denote the maximum of $s_i$ and put $u=s_0/m$. By \eqref{eq:basic} and Lemma~\ref{lem:transfer},
\begin{equation}\label{eq:u}
  u\le3\sqrt q+450ta,\qquad
  u\le 8.1q+4.1\sqrt{a q}+450ta.
\end{equation}
On the remaining regular sites we have $R_i=s_i+r_i\le1.01r_i\le2.02q$. For the first bound use $s_i^2\le\theta R_i$ and $\sqrt\theta/m\le2$. For the second use the estimate $s_i\le 2zR_i+\sqrt{\theta(1-p^2)R_i}+2\theta(1-p^2)$ in the proof of Lemma~\ref{lem:transfer}, with $z\le t$. Here $2\theta(1-p^2)/m\le16ma\le 9ta$. On every nonregular site use $s_i\le450te$.

By \eqref{eq:load} and $u\le p$,
\[
 Y\le(b+f)s_0+(H+f)(s_*-s_0)\le bm(hp+u)+mf .
\]
In \eqref{eq:score}, the $2mf$ is absorbed by $\Phi\ge f$ since $2m<1$. Using \eqref{eq:neg} and $2Dm=t(1+t)$ yields
\begin{equation}\label{eq:coarse}
 P\le M-Mt^2+bt(1+t)\bigl(hp+u+70ta\bigr).
\end{equation}
Since $P\ge M$, the first bound of \eqref{eq:u} gives
\begin{equation}\label{eq:boot}
      t\le1.08\lambda(hp+3\sqrt q).
\end{equation}
For $a\le1$ the coefficient of $t$ brought to the left is at least $1-\lambda-520\lambda(1+t)$, using $t\le3\lambda$. For the second bound compare \eqref{eq:coarse} to the value $M-Mt^2+Ht(1+t)$ of \eqref{eq:profile} at this same $t$. We assumed $P$ at least the maximum of that profile. Hence
\[
              ha\le8.1q+4.1\sqrt{a q}+520ta.
\]
It follows that $h\sqrt a\le6.5\sqrt q$. This is clear when $q\ge h^2/16$. Otherwise \eqref{eq:boot} gives $520t\le0.13h$, so after multiplication by $h$ we have $0.87(h\sqrt a)^2\le8.1q+4.1(h\sqrt a)\sqrt q$. Returning to \eqref{eq:boot} and using $1.08[6.5(1-a)+3\sqrt a]\le7.5$ proves
\begin{equation}\label{eq:troot}
                      t\sqrt a\le7.5\lambda\sqrt q .
\end{equation}
The bound vanishes at zero loss uniformly in $H/b$. This permits a linear remainder in \eqref{eq:threshold}.

Combining \eqref{eq:si} with \eqref{eq:troot} gives
\begin{align}
 s_i&\le12\lambda r_i+15.8\lambda\sqrt{q r_i}+231\lambda^2q
                         \le28\lambda\max(r_i,q),                         \label{eq:sitefine}\\
 \sum w_{ij}N_{ij}&\le 140 b t m a\le 4100s\lambda^2\Phi.                 \label{eq:negfine}
\end{align}
For the last step use $m\le0.51t$ and $bq=s\Phi$.

\subsection{Two levels of the free-set argument}\label{sec:levels}

Set
\[
  q_0=(1+29\lambda)q,\quad q_1=(1+28\sqrt\lambda)q,\qquad
  I_j=\{i:r_i>q_j\}\quad (j=0,1).
\]
In $I_0$ all labels satisfy $s_i\le28\lambda r_i$ and $r'_i>q$. Equation \eqref{eq:conflict} with $\eta=28\lambda$ shows that $I_1$ is independent, since
$(1-4\sqrt{28\lambda})(1+28\sqrt\lambda)>1$. For this strict inequality use $4\sqrt{28}(1+28/90)<28$ and $\sqrt\lambda<1/90$.

The larger set $I_0$ can be covered by at most four independent sets. For $q=0$ it equals $I_1$. Otherwise split it by nearer shore. Within a shore, each positive edge has $w_{ij}\ge g/2$ and
\[
 G_{ij}\ge(1-4\sqrt{28\lambda})\min(r_i,r_j)>0.75q .
\]
Three such edges would cost more than $\Phi=gq$. Each shore therefore has at most two edges and is bipartite. This proves the assertion. By Lemma~\ref{lem:free} the $wU$-weights incident to $I_1,I_0$ are bounded respectively by $H+f$ and $4(H+f)$.

Let $u_j=\max_{i\notin I_j}s_i/m$. The anchors are eligible and $u_0\le u_1\le p$. Define
\[
  l=\min(3h,1-h), \qquad Z=h p + l u_1+(1-h-l)u_0 .
\]
Since an edge incident to neither set has $L_{ij}\le m u_0$, the two bounds on incident weight give
\begin{align}
 Y/m&\le (b+f)u_0+\min\{b+f,4(H+f)\}(u_1-u_0)+(H+f)(p-u_1)\notag\\
    &\le b Z+4 f .                                                        \label{eq:Y}
\end{align}

\begin{lem}\label{lem:Z}
With the notation above,
\begin{equation}\label{eq:refined}
 Z^2\le h^2+4Cq,\qquad
 C=\min\{1+86\lambda,\,(1-h)(1+29\sqrt\lambda)\}.
\end{equation}
\end{lem}
\begin{proof}
Put $Z_j=hp+(1-h)u_j$. If $q\ge1/2$ or $h=1$, use $Z\le1$ and $C\ge1-h$. Otherwise take a label $k$ with $s_k=s_*$ and a label $i$ attaining $u_j$. Orient the diameter so that $x_i=r_i$. Use the law $\nu=h\delta_k+(1-h)\delta_i$ in \eqref{eq:joint}. The reverse triangle inequalities with both anchors give
\[
                  d_{ik}\ge |x_k-x_i|+|s_k-s_i|.
\]
Writing $\bar x=h x_k+(1-h)x_i$, we obtain
\begin{align*}
 \bar x(1-\bar x)-h(1-h)(x_k-x_i)
       &= h^2/4+(1-h)x_i-(\bar x-h/2)^2,\\
 \bar s-h(1-h)(s_k-s_i)&=h^2s_k+(1-h^2)s_i .
\end{align*}
The first square is the source of the factor $1-h$ in the threshold. Since $x_i\le q_j$ and $s_i\le28\lambda q_j$ by \eqref{eq:sitefine}, for $0\le z\le1/2$ the joint test implies
\[
 mZ_j z-A_j z^2\le\theta/4,\qquad
 A_j=h^2(1/4+m)+(1-h)(1+56\lambda)q_j .
\]
Here $mZ_j\le A_j$. Indeed \eqref{eq:boot} gives $mh\le4\lambda(h^2+q)$, while $s_i\le37\lambda q$. For $q<1/2$ one has $A_j\ge(h^2+q)/12$ by splitting at $h=1/2$. For the bound on $mh$ use $m\le0.51t$ and $2h\sqrt q\le h^2+q$. This permits $z=mZ_j/(2A_j)$ if $A_j>0$, and the case $A_j=0$ is immediate. Using $m^2=\theta(1/4+m)$ gives
\[
                     Z_j^2\le h^2+4(1-h)(1+56\lambda)q_j .
\]

Take the convex combination of $Z_0,Z_1$ giving weight $l/(1-h)$ to $Z_1$. Its value is $Z$. By convexity of the square, the coefficient of $4q$ is bounded by
\[
 (1+56\lambda)\big[(1-h-l)(1+29\lambda)+l(1+28\sqrt\lambda)\big].
\]
Using just the larger level bounds this by $(1-h)(1+29\sqrt\lambda)$. Using $l\le3h$ and $84\sqrt\lambda<1$ instead gives the bound $(1+56\lambda)(1+29\lambda)\le1+86\lambda$.
\end{proof}

\subsection{Optimization and rigidity}

Put $B=\min\{b,\sqrt{H^2+4Cb^2\Phi/g}\}$, so that $bZ\le B$. Applying \eqref{eq:negfine} and \eqref{eq:Y} in \eqref{eq:score} gives
\begin{align}
 P-M&\le-Mt^2+Bt(1+t)-(1-14\lambda-4100s\lambda^2)\Phi\notag\\
 &\le\frac{B^2}{4(M-B)}-(1-14\lambda-4100s\lambda^2)\Phi .\label{eq:finish}
\end{align}
Here $s=b/g$, $f\le\Phi$, $8m\le13\lambda$ and $1-D\le9\lambda^2$. Factoring $B^2-H^2$ and using $M-B\ge W(1-2\lambda)$ gives
\[
 \frac{B^2}{4(M-B)}-\frac{H^2}{4(M-H)}
 \le\frac{M(B^2-H^2)}{4(M-B)^2}
 \le(1+5\lambda)Cs\lambda\,\Phi .
\]
For $\Phi>0$ the right side of \eqref{eq:finish} is therefore strictly
below $H^2/[4(M-H)]$ provided that, with $w=1/\lambda$, we have
\begin{equation}\label{eq:absorption}
                    (1+5\lambda)Cs+14+4100s/w<w .
\end{equation}
Under \eqref{eq:threshold}, the left side is at most $s+92s/w+14+4100s/w\le s+4206$. Under \eqref{eq:mass-threshold}, use $(1+5\lambda)C\le(1-h)(1+30\sqrt\lambda)$ and $(1-h)s\le w$. The left side is at most
\[
       (1-h)s+30\sqrt{s}+14+(4100/96)\sqrt{s} < (1-h)s+96\sqrt{s} .
\]
Thus \eqref{eq:finish} proves the bound and forces $\Phi=0$ at equality. If $H=0$ this already contradicts $t>0$ by \eqref{eq:boot}. Suppose $H>0$.

Then $a=0$ by \eqref{eq:troot}. By \eqref{eq:sitefine} every $r_i>0$ gives a fractional bit. All these labels form the free set $I_1$. Indeed $q=0$ gives $I_1=\{i:r_i>0\}$, and $s_i\le28\lambda r_i<r_i$ on this set. Every remaining label coincides with an anchor by \eqref{eq:coord}. Since $f=0$ and every fractional bit takes both values with positive probability, every assignment to $I_1$ with these fixed shores is optimal. In particular each of its labels sees equal weights to the anchors and
\[
                   P=DM+D\sum_{i\in I_1}d_i s_i\le DM+2DHm .
\]
Since isolated labels were removed, equality gives $\sum_{i\in I_1}d_i=2H$, $s_i=m$ there, and $t=H/[2(M-H)]$ by \eqref{eq:profile}. Equality in \eqref{eq:basic} forces $x_i=1/2$. The mass test \eqref{eq:three} is tight at $u=t/(1+t)>0$. Splitting this mass equally between any two fractional labels $i,j$ preserves the anchor contributions and adds $u^2\rho_{ij}$ to the test. Only four labels are used. They therefore coincide. This proves all of Theorem~\ref{thm:main} except the sharpness example.

\subsection{Five labels and a uniform linear remainder}\label{sec:fifth}

With a fifth label we can test two adjacent vertices together with a third
vertex and the two anchors. We shall keep a factor $1-H/b$ in both
error terms, so the estimate stays uniform as $H$ approaches $b$.

\begin{thm}\label{thm:fifth}
Suppose $b>0$ and
\begin{equation}\label{eq:fifth}
                    W\ge \frac{b(b-H)}{g}+8192b .
\end{equation}
Then the value and rigidity of Theorem~\ref{thm:main} hold for $A_5$
and $A_\infty$, including when $H=b$. Under the inputs of
Section~\ref{sec:tensor} the same formula gives $\Gamma_K$.
\end{thm}
\begin{proof}
Take a CAT$(0)$ table with $C_5(\rho)\le1$ and $P$ at least
\eqref{eq:value}. We may assume $t>0$. Put $\beta=1-h$.
The estimates through \eqref{eq:negfine} and the independence of
$I_1$ in Section~\ref{sec:levels} used only $\lambda\le2^{-13}$
among the size hypotheses. All of them apply here.

\para{Bounding the total error.}
Using $Y\le(b+f)mp$ and $f\le\Phi$ in \eqref{eq:score} and
applying \eqref{eq:neg} gives
\[
 P\le M-Mt^2+bt(1+t)(p+70ta)-D(1-2mp)\Phi .
\]
Since $t\le3\lambda$, we have $p+70ta=1-(1-70t)a\le1$.
Thus $P\ge M$ gives $t\le\lambda/(1-2\lambda)\le1/8190$.
For $\beta=0$ the first three terms are at most the profile
\eqref{eq:profile} at $t$. Hence $\Phi=0$ and the equality argument
following \eqref{eq:absorption} applies. Assume henceforth $\beta>0$.

We claim that
\begin{equation}\label{eq:smallerror}
 t^2 a\le94\beta\lambda^2 q,\qquad
 \sum w_{ij} N_{ij}\le6712\beta s\lambda^2\Phi .
\end{equation}
For $h\le2/5$ the first bound follows from \eqref{eq:troot} since
$7.5^2<94\cdot 3/5$. Otherwise use the maximum $u_1$ outside $I_1$.
By \eqref{eq:load},
\[
 Y\le (H+f)mp+(b-H)mu_1=bm(hp+\beta u_1)+fmp.
\]
Substitution in the score and comparison with \eqref{eq:profile} at
the same $t$ give $ha\le\beta u_1+70ta$.

For a regular label outside $I_1$,
$R_i\le1.01(1+28\sqrt\lambda)q\le1.33q$.
Repeat the transfer estimate for \eqref{eq:u} with $z=pt/(1+t)$.
Since $2z/m\le4$, $\sqrt\theta/m\le2$ and
$2\theta(1-p^2)/m\le8ta$, we obtain, including the nonregular labels,
\[
                 u_1\le5.4q+3.3\sqrt{aq}+450ta .
\]
Now $h-(70+450\beta)t>0.35$, so
$0.35a\le5.4\beta q+3.3\beta\sqrt{aq}$. If $q=0$ then $a=0$.
Otherwise $X=\sqrt{a/(\beta q)}$ satisfies
$0.35X^2\le5.4+3.3\sqrt{0.6}\,X$, giving $X<9.5$.
Since $t\le1.001\lambda$, this proves the first inequality
in \eqref{eq:smallerror}. The second follows from \eqref{eq:neg},
$m\le0.51t$ and $bq=s\Phi$.

\para{Conflicting labels.}
Put
\[
 q_*=(1+1024\lambda)q,\qquad I=\{i:r_i>q_*\}.
\]
We first show that the graph on $I$ is bipartite. Use $I_0=\{i:r_i>(1+29\lambda)q\}$ as before. Then $I\subseteq I_0$, and every edge there has
\[
 \min\{v_i v_j,(1-v_i)(1-v_j)\}+G_{ij}/2\ge0.75\min(r_i,r_j)
\]
by the proof of \eqref{eq:conflict}. If there is an edge between labels on the same nearer shore, its $G_{ij}/2$ alone exceeds $0.375q$ when $q>0$. For a distinct edge $kl$ the preceding bound uses $f/g$ only once. In detail, if $ij$ is the same-shore edge, then
\[
 q\ge \tfrac12G_{ij}+\bigl(f/g+\tfrac12G_{kl}\bigr)
          > (0.375+0.75)q ,
\]
since both weights are at least $g/2$. Thus a same-shore edge must be the only edge. In that case put its ends in different parts and assign the remaining labels arbitrarily. Otherwise the nearer shores themselves give a bipartition. At $q=0$ there are no edges.

On every edge within $I$ both $r$ values are at most $4q$. Otherwise the smaller is at most $q/0.75$ and the larger exceeds three times the smaller. Write these radii as $u<v$. On the same shore $Q_{ij}\le v+u<2(v-u)$. On opposite shores $|x_i-x_j|=1-v-u>1/3$ since $v\le1/2$ and $u<v/3$. Either way $Q_{ij}\le3|x_i-x_j|$. In the comparison proof take $\eta=28\lambda$. Writing $l_0=|x_i-x_j|$, we have $C-l_0\le9\eta Q_{ij}^2/(2l_0)\le13.5\eta Q_{ij}$ for the comparison length $C$. Thus that proof gives
\[
 E_{ij}\ge\frac{(1-2.1\eta)^2}{1+15.6\eta}(Q_{ij}-l_0),\qquad
 G_{ij}\ge(1-23\eta)(Q_{ij}-l_0).
\]
Repeating \eqref{eq:conflict} gives $q\ge(1-644\lambda)\min(r_i,r_j)$, contrary to $(1-644\lambda)(1+1024\lambda)>1$.

Consequently all labels outside $I$ and all endpoints of edges inside $I$ have $s_i\le L:=112\lambda q$ by \eqref{eq:sitefine}. For each such edge orient the diameter so $x_i+x_j\le1$. We have
\begin{equation}\label{eq:conflictdist}
                         d_{ij}\ge x_i+x_j-2q_* .
\end{equation}
Indeed $G_{ij}\ge V_{ij}-d_{ij}$ and $V_{ij}+2\min(v_i v_j,(1-v_i)(1-v_j))=\min(v_i+v_j,2-v_i-v_j)$. The function $y\mapsto\min(y,2-y)$ is $1$-Lipschitz. By \eqref{eq:corners} and $|v_i-x_i|\le s_i$, we get
$d_{ij}\ge x_i+x_j-2L-2q$, which implies \eqref{eq:conflictdist}.

\para{Fractional matching.}
Distribute the probability weights $w_{ij}U_{ij}/(b+f)$ to the endpoint of each edge with larger $s_i$, breaking ties arbitrarily. Denote the resulting law by $\alpha$. It has mean height $Y/(b+f)$. By \eqref{eq:load} every independent set in $I$ has mass at most
\[
               h'=\frac{H+f}{b+f},\qquad \beta'=1-h' .
\]
Pair as much mass in $I$ as possible along its edges, using equal amounts at the two ends of each pair. The total paired amount counted once is at least $\alpha(I)-h'$. Indeed, in a bipartite graph with vertex capacities $\alpha_i$, max-flow min-cut gives this maximum as the least weight of a vertex cover. Use the two parts of the bipartition of $I$ as layers, with the vertex capacities on source and sink arcs. Direct each edge of $I$ from the first part to the second with capacity two. A minimum cut has capacity at most one, so it cuts no such edge. The complement in $I$ of a cover is independent.

\para{Reduction to three labels.}
Regard each flow of size $z$ on $ij$ as a component of weight
$2z$ with law $(\delta_i+\delta_j)/2$. Make all remaining mass
into singleton components. Assign a number $\sigma$ to each component
according to the following table.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Component & $\sigma$ & Information used in the test\\
\midrule
Singleton outside $I$ & $1$ & $r_i\le q_*$ and $s_i\le L$\\
Pair on an edge of $I$ & $1/2$ & \eqref{eq:conflictdist} and $s_i,s_j\le L$\\
Unrestricted singleton & $0$ & $s_i\le m$\\
\bottomrule
\end{tabular}
\end{center}
Initially the unrestricted singletons are the unmatched mass in $I$.
For flow value $\zeta$ the weighted mean of $\sigma$ is
$R=1-\alpha(I)+\zeta\ge\beta'>0$. Retain a fraction $\beta'/R$
of each component with $\sigma>0$ and convert the rest to unrestricted
singletons at its original labels. This preserves the law $\alpha$
and gives mean exactly $\beta'$. Call the retained singletons of
number one \emph{low}.

Let $\pi_c$ be the law of component $c$. Its new weight vector belongs to
\[
 \left\{a\ge0:\ \sum_c a_c=1,\quad\sum_c a_c\sigma_c=\beta'\right\}.
\]
Write this vector as a convex combination of extreme points. On the
support of each extreme point the columns $(1,\sigma_c)$ are linearly
independent, since a dependence would permit small perturbations in
both directions. Thus each point uses at most two components and,
if two, their numbers differ. In particular it uses at most one pair.
The associated laws $\nu=\sum_c a_c\pi_c$ each use at most three
labels, and their convex combination is exactly $\alpha$. We keep
the components separate in the algebra even when a label occurs twice.
In the mass test repeated labels simply merge.

\para{The joint test.}
For any such law $\nu$, we claim
\begin{equation}\label{eq:matched}
 \bar s+\bar x(1-\bar x)-\tfrac12\nu^\top d\nu
     \le A:=(1/4+m)(h')^2+\beta'(1+1360\lambda)q.
\end{equation}
Here bars denote means under $\nu$. To prove the claim, assign each low label to its nearer endpoint. Assign a pair to the endpoint for which the sum of the two $x$ coordinates measured from it is at most one. Let $b_0,b_1$ be the sums of component mass times component number assigned to the two endpoints. Thus $b_0+b_1=\beta'$. Dropping the square $(\bar x-b_1-h^\prime/2)^2$ gives
\[
   \bar x(1-\bar x)\le (h')^2/4+b_0\bar x+b_1(1-\bar x)-b_0 b_1 .
\]
Put $D_\nu=\tfrac12\nu^\top d\nu$. We verify
\begin{equation}\label{eq:matchingcost}
 D_\nu\ge b_0(\bar x-q_*)+b_1(1-\bar x-q_*)-b_0 b_1
                           +\bar s-(h')^2m-3\beta'L .
\end{equation}

If there is an unrestricted single label $k$ of mass $u$, the other component is either a low label or a pair, since $\beta'>0$. Orient it towards $0$. For a low label $i$,
\[
       x_i\le q_*,\qquad d_{ik}\ge x_k-q_*+s_k-L.
\]
For a pair $i,j$ use \eqref{eq:conflictdist} and
\[
 d_{ik}+d_{jk}\ge x_k-q_*+s_k-L .
\]
Indeed average the lower bounds $d_{ij}$ and $2x_k-x_i-x_j+2s_k-s_i-s_j$. In the low case the low mass is $\beta'$, and in the pair case each of the two masses is $\beta'$. Including the internal contribution $(\beta')^2d_{ij}$ in the latter case gives in both cases
\[
                  D_\nu\ge \beta'(\bar x-q_*)+u\beta'(s_k-L).
\]
In the low case we used $\bar x\le u x_k+\beta' q_*$. Since
$1-u\le2\beta'$ and $u\le h'$, we have
\[
 \bar s-u\beta'(s_k-L)
 \le uh's_k+(1-u+u\beta')L
 \le (h')^2m+3\beta'L .
\]
This proves \eqref{eq:matchingcost} when an unrestricted singleton occurs.

Without one, $\beta'\ge1/2$ and $\bar s\le L\le3\beta'L$.
Only a pair and a low label need consideration, allowing zero weight for either. Orient the pair to $0$, write $S=x_i+x_j$ and call the low label $k$. Its cross contribution uses
\[
 d_{ik}+d_{jk}\ \ge\
 \begin{cases}
   (S-2q_*)+(x_k-q_*),& x_k\le q_*,\\
   (2-S-2q_*)+(x_k-q_*)-1,& 1-x_k\le q_* .
 \end{cases}
\]
The first follows from the triangle inequality and \eqref{eq:conflictdist}.
For the second, $2x_k-S\ge1-S+x_k-3q_*$ since $1-x_k\le q_*$.
More explicitly, let $z$ be the mass of each pair member and $u=1-2z$
the low mass. Write $R_k$ for the corresponding right side above.
Then $D_\nu\ge z^2(S-2q_*)+zuR_k$. The coordinate terms on the
right of \eqref{eq:matchingcost} are precisely
\[
 z^2(S-2q_*)+zuR_k+u^2(r_k-q_*)
\]
by substituting $(b_0,b_1)=(z+u,0)$ or $(z,u)$, respectively,
and $\bar x=zS+ux_k$. Here $r_k$ refers to the chosen nearer shore
and the last term is nonpositive. This proves \eqref{eq:matchingcost}, hence \eqref{eq:matched} since $\beta'q_*+3\beta'L=\beta'(1+1360\lambda)q$.

\para{Averaging.}
For $q\ge1/2$ the estimate $\bar s\le m$ suffices since $(h')^2+4\beta'q\ge1+(\beta')^2$. Otherwise $h\le h'$ and \eqref{eq:boot} give $mh'\le4\lambda((h')^2+q)$. An unrestricted singleton has mass at most $1-\beta'=h'$ because all other numbers are at most one. Thus $\bar s\le h'm+L\le116\lambda((h')^2+q)\le A$, using $A\ge((h')^2+q)/12$ by splitting at $h'=1/2$. In this case \eqref{eq:joint} gives $\bar s z-Az^2\le\theta/4$
on $[0,1/2]$. For $A>0$ use $z=\bar s/(2A)$ to obtain
$\bar s^2\le\theta A$, also true for $A=0$. By \eqref{eq:basic}
both ranges of $q$ give
\[
         \bar s/m\le\min\{1,\sqrt{(h')^2+4\beta'(1+1360\lambda)q}\}.
\]
Since $\beta'\le\beta$, we may use the common bound $F(h')$, where
\[
 C=\beta(1+1360\lambda),\qquad F(x)=\min\{1,\sqrt{x^2+4Cq}\}.
\]
This function is $1$-Lipschitz by the reverse triangle inequality in the plane. Since $(b+f)(h'-h)=\beta f$, averaging over the mixture gives
\[
        Y/m\le (b+f)F(h')\le bF(h)+fF(h)+\beta f\le bF(h)+2f .
\]
Use $B=bF(h)$ in \eqref{eq:finish}, replacing \eqref{eq:negfine}
by \eqref{eq:smallerror}. The coefficient $4100s$ in the loss estimate
becomes $6712\beta s$. To check the resulting version of
\eqref{eq:absorption}, write $w=W/b\ge\beta s+8192$. Then
\begin{align*}
 (1+5\lambda)Cs+14+6712\beta s/w
 &\le\beta s+14+(1366+6712)\beta s/w\\
 &\le\beta s+8092<w .
\end{align*}
Here $(1+5\lambda)(1+1360\lambda)\le1+1366\lambda$.
Thus positive loss gives a strict inequality. For $\Phi=0$ the
rigidity argument following \eqref{eq:absorption} applies unchanged.
\end{proof}

\section{The three-block threshold and sharp examples}\label{sec:examples}

\subsection{A finite threshold for the three-block value}\label{sec:threeboundary}

A partition into three blocks gives three cuts by merging two blocks.
The best merger may fall short of $M$. If it reaches $M$, the next
merger either ties it or loses at least $g$. We compare these cases
before imposing any size condition on $W$.

\begin{thm}[Three-block transition]\label{thm:threeboundary}
Let $b>0$. Write $E=0$ if $M\le2g$. If $M>2g$, put
\begin{equation}\label{eq:asym}
 r=\min\{b,M/2-g\},\qquad X=M-r-g,\qquad
 E=\frac{[r(r+g)-gX]_+^2}{Xr(r+g)} .
\end{equation}
Then
\begin{equation}\label{eq:envelope3}
 \frac{H^2}{M-H}\le4(L_3-M)\le
                 \max\left\{\frac{H^2}{M-H},E\right\}.
\end{equation}
For every $M\ge2b+2g$ the upper bound is attained on four vertices.

In particular, $L_3=M+H^2/[4(M-H)]$ if
\begin{equation}\label{eq:threeboundary}
 W\ge W_*:=\frac{b(b-H)}g+3b+g
 \qquad\text{or}\qquad b(b-H)\le g^2 .
\end{equation}
Under either condition, if $H>0$ every maximizing partition comes
from a maximizing free set and its fixed shores, up to permutation,
with one possible exception. At $W=W_*$ a partition with crossing
weights $(M-b-g,b+g,b)$ in decreasing order also maximizes.
Such a partition has no internal weight.
\end{thm}

\begin{proof}
Cutting a maximizing free set against its complement gives $M\ge2H$.
Its partition with the two fixed shores has crossing weights
$(M-H,H,H)$, proving the lower bound by \eqref{eq:U}.

For any sorted triple $x\ge y\ge z$, put $\delta=M-x-y$. The two
best mergers have weights $x+y$ and $x+z$. Thus $\delta$ is zero
or at least $g$, and $z\le b+\delta$. For $z>0$ write
\begin{equation}\label{eq:gain}
  4(U-M)=\frac{[u-(y-z)]_+^2}{u}-4\delta,\qquad u=yz/x .
\end{equation}
The fraction is at most $u\le z$ and is taken as zero at $z=0$.
At fixed $x+y$ and $z>0$ it decreases weakly as $y$ increases up to
$(x+y)/2$, strictly while positive. Indeed $xy$ increases in \eqref{eq:U}.

\para{Two optimal mergers.}
If $\delta=0$ and $y=z$, fix the two blocks joined by $x$ on opposite
shores. Assign the vertices of the third block independently to either
shore with probability $1/2$. The expected cut weight is $M$ plus
half the weight internal to that block. Hence the internal weight
vanishes and every assignment is optimal, as in
\cite[proof of Theorem 34]{Wang}. The block is free with half-degree
$y\le H$. Its correction $y^2/[4(M-y)]$ increases strictly with $y$.

\para{One optimal merger.}
If $\delta=0$ and $y>z$, then $y-z\ge g$. For $M\le2g$ this forces
$z=0$. Otherwise $z\le r$. For $z>0$ first decrease $y$ to $z+g$
at fixed $x+y=M$. Now $u=z(z+g)/(M-z-g)$ increases with $z$,
and $[u-g]_+^2/u$ increases strictly once $u>g$. Taking $z=r$ gives
$4(U-M)\le E$, with equality at positive gain only for
$(x,y,z)=(X,r+g,r)$.

\para{No optimal merger.}
Suppose $\delta\ge g$. For $M\le2g$ we have
$4(U-M)\le z-4\delta<0$ since $z\le(M-\delta)/2$. For $M>2g$,
$z\le r+\delta$ follows from $z\le b+\delta$ and
$z\le(M-\delta)/2\le M/2-g+\delta$. Decreasing $y$ to $z$ and
then maximizing over $z$ gives $4(U-M)\le F(\delta)$, where
\[
 Z(d)=\min\{r+d,(M-d)/2\},\qquad
 F(d)=\frac{Z(d)^2}{M-d-Z(d)}-4d,\qquad g\le d\le M .
\]
Use the continuous value at $d=M$. On the first branch
$F'=2v+2v^2-4\le0$ with $v=Z/(M-d-Z)\le1$.
On the other branch $F'=-9/2$. Thus $F(\delta)\le F(g)$.

Set $T=r(r+g)/X$. We have $E=[T-g]_+^2/T\ge T-2g$.
If $X\ge r+2g$, then
\[
 F(g)+4g-T=\frac{(r+g)^2}{X-g}-T
           =\frac{g(r+g)(X+r)}{X(X-g)}<2g .
\]
If $X<r+2g$, then
$F(g)=(M-g)/2-4g<r-3g<T-2g$, since $T>r-g$.
Thus $4(U-M)<E$ in either case. This proves \eqref{eq:envelope3}.

\para{Comparison with the free set.}
Only $M>2g$ needs further discussion. Put $H_c=r+g-gX/r$.
For $H_c\le0$ we have $E=0$. Otherwise
\[
           M-H_c=X(r+g)/r,\qquad E=H_c^2/(M-H_c).
\]
If $r=b$, the inequality $H\ge H_c$ is equivalent to $W\ge W_*$.
It also follows from $b(b-H)\le g^2$ since $M\ge2b+2g$ in this case.
If $r<b$, then $M<2b+2g$, so either condition in
\eqref{eq:threeboundary} implies $b(b-H)\le g^2$. Now $X=r+g$ and
\[
                 H\ge b-g^2/b>r-g^2/r=H_c .
\]
This proves the asserted value. For $H>0$, an asymmetric tie requires
$r=b$ and $W=W_*$. Conversely, at this boundary the stated sorted
triple gives equality by substitution. Its sum is $W$.
The construction below proves attainability in \eqref{eq:envelope3}.
\end{proof}

\para{Realizing a three-block score.} For positive crossing weights $x\ge y\ge z$ with $(x+y)z>xy$, put $p_i$ proportional to $xy,xz,yz$ at the three sites, ordered so that $p_1p_2:p_1p_3:p_2p_3=x:y:z$. These masses are all less than $1/2$. Set
\[
           \rho_{ij}=\frac{1-2p_k}{4p_i p_j}
                    \qquad(\{i,j,k\}=\{1,2,3\}).
\]
These are the sides of a Euclidean triangle since $\rho_{ij}+\rho_{ik}-\rho_{jk}=(1-2p_j)(1-2p_k)/(4p_i p_j p_k)$. Their three row means at $p$ equal $1/2$. The quadratic mass function is concave on the simplex, since every triangle metric is a sum of three cut metrics. Its maximum is therefore 1 in our normalization. Direct substitution gives score $U(x,y,z)$. When the correction vanishes, merge the blocks to obtain a cut. This also proves $L_3\le A_\infty$ directly.

The same construction gives $L_3\le\mathrm{SDP}$, with the latter defined in Theorem~\ref{thm:remainder}. Indeed each triangle metric is a tree metric and is of negative type, meaning $z^\top\rho z\le0$ when $\sum_i z_i=0$. Since $\rho p=\one/2$, the matrix $\one\one^\top-2\rho$ is positive semidefinite. To see this, evaluate its form at $z$ by first subtracting $(\sum_i z_i)p$. Its diagonal is one, so it gives a Gram matrix of unit vectors. Cuts use just two opposite vectors.

\para{Sharpness on four vertices.}
Fix $0\le H\le b$, $0<g\le b$ and $M\ge2b+2g$. Take an edge $AB$
of weight $X=M-b-g\ge b+g$ and two further vertices $C,D$.
The pairs of weights to $(A,B)$ are $(H,H)$ from $C$ and
$(b-H+g,b-H)$ from $D$. There is no edge $CD$.
With $A,B$ opposite, $C$ is free and $D$ must join $B$.
Reversing $D$ loses $g$. Keeping $A,B$ together loses at least
$X-b\ge g$. Thus the maximum cut is $X+b+g=M$, the deficit is
$b$, the gap is exactly $g$ and the free half-degree is $H$.

The free-set partition $\{A\},\{B,D\},\{C\}$ gives $(M-H,H,H)$.
Putting $C,D$ together in the third block gives $(X,b+g,b)$.
Together they attain the upper bound in \eqref{eq:envelope3}.
Since there are only four labels, the triangle realization and
\cite[Corollary 6(i)]{Wang} give
\[
            A_4=A_\infty=B_4=B_\infty=L_3 .
\]
For $H>0$ the partitions tie at $W=W_*$ whenever $b(b-H)\ge g^2$,
precisely the condition that the boundary triple be sorted.
At a tie, $D$ shares a site with $B$ in the first placement and
occupies a third distinct site in the second. For $b(b-H)>g^2$,
decreasing $X$ slightly preserves $b,H,g$ and makes $H_c>H$, so the
asymmetric partition wins strictly.

In Figure~\ref{fig:book} we take $X=9$, $H=5$, $b=6$ and $g=2$.
Then $W=W_*=23<4b$. Both $(12,5,5)$ and $(9,8,6)$ give $841/48$.
At $X=8$ the second score becomes $50/3>16+25/44$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,
  edge/.style={line width=.75pt,slate},spine/.style={line width=1.25pt,ink},
  wt/.style={text=ink,inner sep=1.5pt}]
\path[use as bounding box] (0,-5) rectangle (444,102);
\draw[edge] (20,47)--node[wt,above left] {$5$} (68,85)
 --node[wt,above right] {$5$} (116,47);
\draw[edge] (20,47)--node[wt,below left] {$3$} (68,9)
 --node[wt,below right] {$1$} (116,47);
\draw[spine] (20,47)--node[wt,above=2pt] {$9$} (116,47);
\foreach \x/\y/\v/\pos in {20/47/A/left,116/47/B/right,68/85/C/above,68/9/D/below}{
 \fill (\x,\y) circle (2.65pt) node[\pos=2pt] {$\v$};}
\foreach \x/\l/\r/\b in {220/5/5/12,375/8/6/9}{
 \draw[edge] (\x-48,24)--node[wt,above left] {$\l$} (\x,79)
      --node[wt,above right] {$\r$} (\x+48,24);
 \draw[spine] (\x-48,24)--node[wt,below=3pt] {$\b$} (\x+48,24);
 \fill (\x-48,24) circle (2.65pt) node[below left=2pt] {$A$};
 \fill (\x+48,24) circle (2.65pt);
 \draw[sea,fill=white,line width=1.1pt] (\x,79) circle (3pt);}
\node[above=3pt] at (220,79) {$C$};
\node[below right=2pt] at (268,24) {$B,D$};
\node[above=3pt] at (375,79) {$C,D$};
\node[below right=2pt] at (423,24) {$B$};
\end{tikzpicture}
\caption{A tie at $W=23$. The graph (left) admits a free-set partition (middle)
and an asymmetric partition (right). Open circles mark the third block.
The numbers are edge weights.}\label{fig:book}
\end{figure}

\subsection{An exact formula for heavy edges}

Fix a graph of residual weights of total $W_0$. Add weights $q_e\ge c>W_0$ on a nonempty bipartite set of edges $E_0$, with sum $Q$. Let $M_0$ be the largest residual cut weight among cuts crossing every edge of $E_0$. Let $H_0$ be the statistic \eqref{eq:H} for those optimal cuts, with every endpoint of $E_0$ fixed. Compute all degrees in $H_0$ with residual weights.

\begin{cor}\label{cor:dominant}
For all sufficiently large $Q$, uniformly over allocations with $q_e\ge c$,
\begin{equation}\label{eq:heavy}
 A_4=Q+M_0+\frac{H_0^2}{4(Q+M_0-H_0)}.
\end{equation}
The same holds for $L_3$ and, under \eqref{eq:inputs}, for $\Gamma_K$. Every maximizing $A_4$ table on nonisolated labels has the form of Theorem~\ref{thm:main} when $W_0>M_0$.
\end{cor}
\begin{proof}
Failing to cross any added edge loses at least $c-W_0$. Thus $M=Q+M_0$, $b=W_0-M_0$ and $H=H_0$. A vertex incident to an added edge cannot flip freely. If $b=0$ the value is immediate. Otherwise take $g$ to be the minimum of $b$, $c-W_0$ and the least positive gap among the constrained residual cuts, omitting the last quantity if all are optimal. This $g$ is uniform in the added weights. Now apply Theorem~\ref{thm:main} when $Q+W_0\ge b^2/g+2^{13}b$.
\end{proof}

The limiting coefficient $H_0^2/4$ and the eventual exact three-block value on the right of \eqref{eq:heavy} were already obtained in \cite[Theorem 34 and Corollary 35]{Wang}. Here the rational expression gives $A_4$ exactly, and hence also $\Gamma_K$ under \eqref{eq:inputs}, even when $H_0>0$.

\subsection{An unbounded number of odd cycles}

Take a complete bipartite graph on two shores of $n$ vertices each. Add $a$ vertex-disjoint edges inside the first shore and $c$ new vertices, each joined to one original vertex on each shore. All edges have unit weight. Suppose $a+c<n$. A cut different from the given cut on the original vertices loses at least $n$ original edges. It can recover at most $a+c$ elsewhere. Thus the two original shores are fixed up to reversal, and the new vertices are free, giving
\[
            W=n^2+a+2c,\qquad M=n^2+c,\qquad b=a+c,\qquad H=c .
\]
Whenever $a+c\le(1-\eps)n$ with fixed $\eps>0$, for all sufficiently large $n$ the exact value is
\[
                            n^2+c+\frac{c^2}{4n^2}.
\]
When $a+c>0$ we may take $g=1$. Both $a$ and $c$ can grow linearly with $n$. Thus the scope includes graphs with no dominant edge and arbitrarily many edges required to recover bipartiteness. With $a=c=1$, the gain for this family is $1/(4n^2)$, whereas \cite[Theorem 26, p.~27]{Wang} gives the general deficit-two upper bound $1/(W-4)$.

\subsection{Why the leading coefficient cannot decrease}

The rectangular formula already locates an obstruction. On a triangle with weights $(q,n+1,n)$, $q>n+1$, the maximum cut is $q+n+1$, its free mass is zero and its gap is one. Formula \eqref{eq:U} exceeds that cut exactly for $q<n(n+1)$. We realize the same obstruction with a simple connected graph, and with positive free mass as well.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\path[use as bounding box] (-17,-37) rectangle (407,112);
\foreach \i in {0,...,6}{
 \draw[slate!72] (138,85)--({46*\i},0);}
\node[below=4pt] at (0,0) {$v_0$};
\foreach \i in {1,3,5}{\node[below=4pt] at ({46*\i-6},0) {$v_{\i}$};}
\foreach \i in {2,4,6}{\node[below=4pt] at ({46*\i+6},0) {$v_{\i}$};}
\draw[ink,line width=.85pt] (0,0)--(276,0);
\foreach \i in {1,3,5}{
 \draw[sea,line width=1.05pt] ({46*\i},0)--({46*\i+8},-25)--({46*\i+38},-25)--({46*\i+46},0);
 \fill[sea] ({46*\i+8},-25) circle (2.4pt) ({46*\i+38},-25) circle (2.4pt);}
\draw[slate] (276,0)--(301,0);
\draw[slate,dashed] (301,0)--(341,0);
\draw[slate] (341,0)--(363,0);
\node[slate,below=5pt] at (320,0) {path};
\fill[ink] (301,0) circle (2pt) (341,0) circle (2pt);
\draw[clay,line width=1.1pt] (363,0)--(391,30)--(352,40)--cycle;
\fill[clay] (391,30) circle (3pt) (352,40) circle (3pt);
\fill[ink] (363,0) circle (3pt);
\foreach \i in {0,...,6}{\fill[ink] ({46*\i},0) circle (3pt);}
\fill[ink] (138,85) circle (3.3pt);
\node[above=3pt] at (138,85) {$x$};
\node[clay,above,align=center] at (372,47) {optional\\triangle};
\end{tikzpicture}
\caption{The construction for $n=3$ before choosing the path length. The paths below the baseline force the alternating colors of their endpoints in a maximum cut. Adding the last triangle makes $H=1$.}\label{fig:limit}
\end{figure}

Start from a path $v_0,\ldots,v_{2n}$ and a new vertex $x$ adjacent to every $v_i$. For each $j=1,\ldots,n$ add a path of length three with fresh internal vertices joining $v_{2j-1}$ to $v_{2j}$. Keep the original edge. Extend the path beyond $v_{2n}$ so that exactly $q\ge5n$ edges are not incident to $x$. All edges have unit weight.

The $n$ triangles $xv_{2j-1}v_{2j}$ are edge-disjoint, so $b\ge n$. Alternating the path colors and cutting the spoke to $v_0$ attains $b=n$. At equality every edge outside these triangles is cut. In particular all the added length-three paths are fully cut, forcing their endpoints to be opposite. Thus the colors of the original path and $x$ are fixed up to simultaneous reversal. All remaining vertices are also forced. This proves $H=0$. Flipping $x$ loses one, so $g=1$. Taking the two shores of the graph without $x$ and making $x$ the third block gives crossing weights $(q,n+1,n)$.

To prescribe the proportion of free degree, attach $k\ge0$ unit triangles, each meeting the old graph only at the terminal vertex of the extended path and otherwise disjoint. Every new triangle contributes two to a maximum cut. With the terminal vertex fixed, either of its two fresh vertices can be free but not both. The original vertices are forced up to reversal, and flipping $x$ still loses one. Thus
\[
           W=q+2n+1+3k,\quad M=q+n+1+2k,\quad
           b=n+k,\quad H=k,\quad g=1 .
\]
Put the two new vertices of each triangle in the two blocks not containing its terminal. The crossing weights are now $q+k,b+1,b$.

In fact these examples force a linear remainder even with all mass tests. Put $X=q+k$ and $X_0=b(b+1-k)$. If $X<X_0$ and $X\ge b+1$, then
\begin{equation}\label{eq:three-obstruction}
 U(X,b+1,b)-M=\frac{[b(b+1)-X]^2}{4Xb(b+1)}
                   >\frac{k^2}{4(X+b+1-k)}=\frac{H^2}{4(M-H)} .
\end{equation}
Indeed equality holds at $X=X_0$, and the left fraction times $X+b+1-k$ strictly increases as $X$ decreases below $X_0$.

Fix $0\le h<1$. Choose integers $k$ with $k/(n+k)\to h$ as $n\to\infty$, taking $k=1$ if $h=0$ and positive free degree is desired. Put $q=(b+1)n-1$, which eventually exceeds $5n$. Then $X=X_0-1$ and
\[
                     W=b(b-H)+3b,\qquad Wg/b^2\longrightarrow1-h.
\]
This proves sharpness for each $h<1$, already for $L_3$ and hence
for the tensor exponent under \eqref{eq:inputs}. Taking $k=n^2$ gives
$H/b\to1$ with $H<b$ and $W/b=n+3\to\infty$. Thus even in this
limit the linear remainder in Theorem~\ref{thm:fifth} cannot be
replaced by $o(b)$. Increasing $q$ by one gives $W=W_*$ and, for
$k>0$, a tie between the partitions of Theorem~\ref{thm:threeboundary}.

\subsection{A five-vertex obstruction at the next order}\label{sec:five}

For four-label tests the order of the remainder in \eqref{eq:mass-threshold}
is necessary.

\begin{prp}\label{prp:next}
There are five-vertex weighted graphs with $b\to\infty$, $H=2b/3$,
$g=1$ and $W=b(b-H)+b^{3/2}/250+O(b)$ for which
\[
         A_4>A_\infty=B_\infty=L_3=M+\frac{H^2}{4(M-H)}.
\]
The witness for $A_4$ lies in Euclidean three-space.
\end{prp}
\begin{proof}
Let $n$ tend to infinity, put $\epsilon=1/250$ and take an edge $AB$ of weight $Q=n^2/3+\epsilon n^{3/2}$. Join $i,j$ to $A$ with weight $n/3$ each, to $B$ with weight $n/3+1/2$ each, and to each other with weight $1/2$. Join $k$ to both anchors with weight $n/3-1/2$ each.

With the anchors opposite, every cut has weight $M=Q+n+1/2$ except when both $i,j$ join $B$, which loses one. Cuts keeping the anchors together have weight $O(n)$. Thus $W=Q+2n+1/2$, $b=n$, $g=1$. We may free $k$ and either of $i,j$ by fixing the other at $A$, giving half-degree $2n/3$.

\para{The full value.}
The only middle edge is $ij$, so a free set cannot contain both ends.
Neither anchor can flip freely. Thus $H=2n/3$. Now $W-W_*=\epsilon n^{3/2}-n-1/2>0$ eventually. Theorem~\ref{thm:threeboundary}
gives $L_3=M+H^2/[4(M-H)]$, and the five-vertex metric theorem
\cite[Theorem 8, p.~12]{Wang} gives $B_\infty=L_3$. Thus $A_\infty$
has the same value. For the strict comparison below, put $\delta=n^{-1/2}$.
Then $H^2/[4(M-H)]=1/3-\epsilon\delta+O(\delta^2)$.

\para{The four-label placement.}
Use $d$ for the unscaled distances and $\rho=(1-t^2)d$, with $t=\sqrt2/n$. In the coordinates of \eqref{eq:coord} put
\[
 d_0=1/4,\quad \eta=3d_0/8,\qquad
 x_i=x_j=1/3,\quad x_k=1/3+\eta\delta,\qquad
 s_l=t\sqrt{x_l(1-x_l)-L_l\delta},
\]
where $L_i=L_j=0.251d_0$ and $L_k=0.1d_0$. Place the anchors one unit apart on the first axis. As in the comparison triangles of Section~\ref{sec:diameter}, use first coordinate $x_l+(2x_l-1)s_l$ and transverse radius
\[
            2\sqrt{x_l(1-x_l)s_l(1+s_l)}
               = R\delta+O(\delta^2),\qquad R=4/(3\sqrt3).
\]
In the transverse plane choose angles $\varphi,-\varphi,0$ for $i,j,k$, with $0<\varphi<\pi/2$ and $2R\sin\varphi=d_0$. Thus
\[
   d_{ij}=d_0\delta+O(\delta^2),\qquad
   \lim\frac{d_{ik}}{d_0\delta}=\lim\frac{d_{jk}}{d_0\delta}
       =\sqrt{9/64+1/[2(1+\cos\varphi)]}<0.64 .
\]
For each distinct middle pair $l,m$ we therefore have
$d_{lm}<\delta(\sqrt{L_l}+\sqrt{L_m})^2$ for large $n$.

A test missing an anchor has limiting value at most $2/3$, uniformly, since all middle labels coalesce. With both anchors present at most two middle labels can occur. For their conditional probability vector $\nu$ the pair inequalities give
\[
 \tfrac12\nu^\top d\nu\le \delta\sum_l\nu_lL_l,\qquad
       \bar s^2\le t^2\left(\bar x(1-\bar x)-\tfrac12\nu^\top d\nu\right).
\]
For the first inequality use $uv(\sqrt{L_l}+\sqrt{L_m})^2\le uL_l+vL_m$ when $u+v=1$. The second follows by Jensen. With total middle mass $z$, completing the square in the anchor split as in \eqref{eq:joint} gives
\[
  2\mu^\top d\mu\le1+4z\bar s-4z^2\left(\bar s+\bar x(1-\bar x)-\tfrac12\nu^\top d\nu\right)
                      \le 1+t^2 .
\]
This upper bound permits even an unconstrained split of the anchor masses. Thus $C_4(\rho)\le1$.

Finally the score satisfies
\begin{align*}
 P-M&=-t^2 M+(1-t^2)\left[-\tfrac13+\tfrac{2n}3(s_i+s_j+s_k)
                       +\tfrac12 d_{ij}+O(n^{-1})\right]\\
 &=\tfrac13+\left[-2\epsilon+\eta/3-2L_i-L_k+d_0/2\right]\delta+O(\delta^2).
\end{align*}
Here the first-order change in $x_k(1-x_k)$ is $\eta\delta/3$. The gain over the full optimum is $(0.023d_0-\epsilon)\delta+O(\delta^2)$, positive since $0.023d_0-\epsilon=7/4000$.
\end{proof}

\section{Exactness from four-label tests alone}\label{sec:ptolemy}

We now drop the CAT$(0)$ assumption, retaining Ptolemy and the mass tests on four labels. As in Section~\ref{sec:diameter}, we omit isolated vertices. We first give a short sharp-order bound when the maximum cuts are isolated under single-vertex flips. We then prove exactness for arbitrary free sets at a coarser threshold.

\begin{thm}\label{thm:four}
For $b>0$ the value and maximizers in Theorem~\ref{thm:main} hold with $B_4$ and $B_\infty$ in place of $A_4$ and $A_\infty$ under either condition
\[
             H=0,\quad W\ge b^2/g+16b
       \qquad\text{or}\qquad
             W\ge 2^{25}b^2/g .
\]
The second assertion, including attainment and rigidity, has a separate Lean proof.
\end{thm}

\subsection{Isolated optimal cuts}\label{sec:isoclip}

For the clipping estimate through \eqref{eq:t20} assume only $W\ge17b$, Ptolemy and the mass tests on triples. Keep the coordinates \eqref{eq:coord} and suppose $P\ge M$. Suppose $t>0$. Since $t^2\le b/W\le1/17$ we have $t<1/4$. In this subsection only, use modified cut probabilities. Set
\[
 L=\frac{2(1-t)}{1-2t},\quad \alpha=2Lm=\frac{2t}{1-2t},\quad
 c_i=\min\{r_i,(L-1)s_i\},\qquad v_i=\frac{x_i-c_i}{1-2c_i}.
\]
Here $s_i\le c_i\le(L-1)m<1/2$. As before put $V_{ij}=Q(v_i,v_j)$, $U_{ij}=1-V_{ij}$ and $f=M-\sum w_{ij}V_{ij}$. Temporarily suppress the pair indices and write $S=s_i+s_j$, $B=S+2s_i s_j$, $C=c_i+c_j-2c_i c_j$. Then
\begin{equation}\label{eq:isolated}
            d_{ij}-V=(B+C)U+(B-C)V-E\le U(LS-E).
\end{equation}
In fact $B+C\le LS$. Since
\[
 C-B=(c_i-s_i)(1-2c_j)+c_j(1-2s_i)-s_j(1+2s_i),
\]
if $c_j=(L-1)s_j$, then
$C-B\ge[(L-1)(1-2m)-(1+2m)]s_j=0$ since $c_i\ge s_i$ and $s_i\le m$. The case $c_i=(L-1)s_i$ is symmetric. Otherwise both bits are deterministic. For $V=0$ use $B+C\le LS$, and for $V=1$ use the diameter.

Summing gives $\theta M+f\le P/D-M+f\le\alpha(b+f)$. Consequently
\begin{equation}\label{eq:t20}
       16\le W/b-1\le\frac{2(1-t^2)}{t(1-2t)},\qquad t\le1/5 .
\end{equation}
The last implication follows from $(5t-1)(3t-1)\ge0$ and $t<1/4$.

Now assume $H=0$, $W\ge b^2/g+16b$ and four-label tests. For any two distinct labels condition on all other bits. The optimal corners cannot be adjacent, since a single free vertex of positive degree would contradict $H=0$. Thus
\begin{equation}\label{eq:parity}
       f/g\ge\min(U,V)\ge v_i(1-v_i)+v_j(1-v_j).
\end{equation}
For the second inequality the differences from $U,V$ are $(1-v_i-v_j)^2$ and $(v_i-v_j)^2$, respectively.

Take $\nu$ uniform on $i,j$ in \eqref{eq:joint}. When $S\ge2\theta$, take $z=\theta/S$ to get
\begin{align*}
 S^2&\le\theta(2S+4\bar x(1-\bar x)-d_{ij})\\
    &=\theta\bigl(S+a_i+a_j-2s_i s_j+E\bigr)
      \le\theta(LS+f/g+E).
\end{align*}
Here $a_i=c_i(1-c_i)+(1-2c_i)^2v_i(1-v_i)$ and we used \eqref{eq:parity}. For $S<2\theta$ the final bound holds because $L\ge2$.

Average $S,E$ with weights $w_{ij}U_{ij}/(b+f)$, writing bars for these means. By convexity, $\bar S^2\le\theta(L\bar S+f/g+\bar E)$. Put $\beta=1-\alpha>0$. Since $L\bar S\le\alpha$, summing \eqref{eq:isolated} and using $\beta g\le b$ gives
\[
 \theta M\le b(L\bar S-\bar E)-\beta f
 \le L(b+\beta g)\bar S-(\beta g/\theta)\bar S^2
 \le\frac{\theta L^2(b+\beta g)^2}{4\beta g}.
\]
Put $w=W/b$, $s=b/g\ge1$ and $A=L^2/(4\beta)=(1-t)^2/[(1-2t)(1-4t)]$. Then
\begin{align*}
 w-s&\le1+(1-1/A)(w-1)+2\beta+\beta^2/s\\
    &\le1+\frac{2(1+t)(4-7t)}{(1-t)(1-2t)}+3\beta
      =\frac{12}{1-t}\le15 .
\end{align*}
The second line uses \eqref{eq:t20}. This contradicts $w\ge s+16$ and proves the first assertion.

\subsection{The exact transition for isolated cuts}\label{sec:isolatedexact}

\begin{thm}[Finite sharp threshold]\label{thm:isolatedexact}
Suppose $H=0$, $s=b/g\ge1024$ and
\begin{equation}\label{eq:exacttransition}
                         W\ge b^2/g+3b+g .
\end{equation}
Then $B_4=M$, and the only maximizing tables on nonisolated vertices are maximum cuts. For every such $b,g$ the threshold cannot be decreased. For $g=1$ and integral $b\ge1024$ it cannot be decreased by one even among connected simple unweighted graphs.
\end{thm}

\begin{proof}
The sharpness assertions follow from Section~\ref{sec:examples}. Take a triangle with weights $Q,b+g,b$ and $Q$ just below $b(b+g)/g$. In the unit construction take $k=0$, $n=b$ and $q=n(n+1)-1$ base edges. Then $W=b^2+3b$, one below the threshold for $g=1$. In both cases \eqref{eq:U} beats $M$ and the triangle placement is feasible.

As before suppose $P\ge M$ and $t>0$. This time use $m_0=\max_i s_i$ in the clipping rule, namely
\[
 L=2/(1-2m_0),\quad \alpha=2Lm_0,\quad
 c_i=\min\{r_i,(L-1)s_i\},\qquad v_i=(x_i-c_i)/(1-2c_i).
\]
Since $m_0\le m$ the proof of \eqref{eq:isolated} still works, with $m_0$ replacing $m$ in the cancellation. Put $p_i=\min(v_i,1-v_i)$, $A_i=p_i(1-p_i)$ and $q=f/g$. Conditioning on every other bit gives $p_i\le q$. We first establish
\begin{equation}\label{eq:scales}
             t\le2.2/s,\qquad 0<q\le5,\qquad m_0\le4.3q/s .
\end{equation}
Indeed $t\le1/32$, so $m_0\le0.52t$, $L\le2.08$ and $\alpha\le4.16m_0$. Summing \eqref{eq:isolated} gives
\[
       \theta M+(1-\alpha)qg\le\alpha b .
\]
Thus $m_0>0$, $\theta\le4.16m_0/s$ and $t^2\le 2.2t/s$. This improved bound gives $\alpha\le4.16\cdot0.52\cdot2.2/s$ and $q\le s\alpha/(1-\alpha)<5$. At a label attaining $m_0$, \eqref{eq:basic} and $a_i\le c_i+A_i$ give
\[
       m_0^2\le\theta(Lm_0+q)\le(4.16m_0/s)(2.08m_0+q).
\]
This proves \eqref{eq:scales}.

\para{Slack at all but one edge.}
Call an edge exceptional if
\[
                      q-A_i-A_j<q^2/16 .
\]
By \eqref{eq:parity}, $q-A_i-A_j\ge(p_i-p_j)^2$. On an exceptional edge $q-q^2/16<1/2$, hence $q<0.6$ since $q\le5$. Also $p_i+p_j>q-q^2/16$ and $|p_i-p_j|<q/4$, so $p_i,p_j>q/3$.

There is no third label with $p_k\ge q/3$. To see this, fix the other bits. Activate the three bits independently with probabilities $2p_i,2p_j,2p_k$, tossing fair coins on the active ones and taking their more likely values otherwise. With any active bit at most half the resulting assignments are optimal, since no two adjacent corners can both be optimal. With all three active, at most three of the eight corners are optimal. Indeed an independent set of four vertices of the cube is a parity class, and the sums of cut weights over the two parity classes are equal because the cut polynomial has degree at most two. Four optimal vertices in one class would make all eight optimal. The probability of any activation is $1-\prod_{l=i,j,k}(1-2p_l)$.
Half of this, plus one eighth of the probability $8p_i p_j p_k$ of three
activations, bounds the probability of loss from below. Consequently
\[
 q\ge A_i+A_j+(p_i-p_j)^2+
 p_k\bigl[(1-2p_i)(1-2p_j)+p_i p_j\bigr].
\]
Writing $u=(p_i+p_j)/2$, the bracket is
\[
    (1-2u)^2+u^2-\tfrac54(p_i-p_j)^2
         \ \ge\ 1/5-5q^2/64>0.17 .
\]
This contradicts exceptionality if $p_k\ge q/3$. Thus there is at most one exceptional edge.

Its weight is at most $3g/2$. Otherwise condition on all bits except its two ends. If at most one corner is optimal, the conditional expected loss divided by $g$ is at least $p_i+p_j-p_i p_j$. If two are optimal, they are nonadjacent and must be the crossed corners since the mixed difference is $-2w_{ij}<0$. The two remaining losses are at least $g$ each and sum to $2w_{ij}>3g$. The probability of a losing corner is at least $p_i+p_j-2p_i p_j$, and each individual corner has probability at least $p_i p_j$. Again the normalized conditional loss is at least $p_i+p_j-p_i p_j$. Averaging gives $q\ge A_i+A_j+(p_i-p_j)^2+p_i p_j$, impossible since $p_i p_j>q^2/9$.

\para{Recovering the linear term.}
Use the same averages as in Section~\ref{sec:isoclip}. The exceptional edge carries mass at most $3/(2s)$, so
\[
       \overline{A_i+A_j}\le q-q^2/17 .
\]
Before substituting \eqref{eq:parity}, the two-label test in the isolated-cut proof gives $S^2\le\theta(LS+A_i+A_j+E)$. Hence
\[
    \bar S^2\le\theta(L\bar S+q-q^2/17+\bar E).
\]
Let $r=(1-\alpha)(1+q/17)$. Since $(1+q/17)(q-q^2/17)\le q$, summing \eqref{eq:isolated} as before gives
\[
   \theta M\le b(L\bar S-\bar E)-(1-\alpha)gq
       \le L(b+rg)\bar S-\frac{rg}{\theta}\bar S^2,
\]
where $rg\le b$. After optimization this implies
\begin{equation}\label{eq:sharpcontr}
              M/g\le\frac{L^2}{4r}(s+r)^2 < (s+1)^2 .
\end{equation}
For the strict inequality use \eqref{eq:scales} to obtain
\[
  1+q/30<r\le1+q/17,\qquad
  L^2/4\le1+5m_0\le1+q/45,\qquad
  \left(\frac{s+r}{s+1}\right)^2\le1+q/5000 .
\]
Indeed the first follows from $4.16\cdot4.3(1+5/17)/1024<1/17-1/30$. Multiplying the last two bounds gives less than $1+q/30$. But \eqref{eq:exacttransition} gives $M/g\ge(s+1)^2$, the required contradiction.
\end{proof}

\subsection{Arbitrary free sets}

Suppose $W\ge2^{25}b^2/g$. Return to \eqref{eq:v} and \eqref{eq:basicround}. Assume $P\ge M$ and $t>0$. Write $\zeta=f/g$. Lemma~\ref{lem:rough} gives
\[
 t\le3b/W,\qquad tb/g\le3/2^{25},\qquad
                \zeta\le9/2^{25}<10^{-6}.
\]
The \emph{modal cut} takes the more likely bit at each vertex with an arbitrary choice at ties. The rounded cut flips these bits independently with probabilities $p_i=r'_i$.

\para{The loss polynomial.}
The modal cut is optimal. To see this, activate each vertex independently with probability $2p_i$ and toss fair coins on the activated set. Conditional on that set, the cut loss is a nonnegative multilinear polynomial of degree at most two on the corresponding Boolean cube. If it does not vanish identically, it is nonzero on at least one quarter of the corners. Indeed fix all variables outside a highest-degree monomial. Its coefficient survives, so at least one of the at most four assignments of its variables gives nonzero loss. A suboptimal modal cut would therefore imply $f\ge g/4$.

Write $\Delta_i$ for the single-flip loss and $T=\{i:\Delta_i=0\}$, $N=V\setminus T$. If $\ell_i$ is the uncut degree then $\Delta_i=d_i-2\ell_i$, $\sum\ell_i=2b$ and $\sum_{i\in T}d_i\le4b$. Let $F(z)$ be the expected loss for flip probabilities $z$. It has zero constant term and linear coefficients $\Delta_i$, so
\[
       f=F(p)=\tfrac12\sum\Delta_i p_i+\tfrac14 F(2p).
\]
In particular $\sum_{i\in N}p_i\le2\zeta$. Every edge inside $T$ joins equal modal colors, since otherwise flipping both ends improves the cut. The joint flip loses $2w_{ij}\ge g$. Every independent subset of $T$ is free. Conditional on no flip in $N$, the loss is twice the weight of edges inside the flipped set. This conditioning has probability at least $1-2\zeta\ge1/2$. We obtain
\begin{equation}\label{eq:conflictsum}
                       \sum_{ij\in E(T)}p_i p_j\le2\zeta .
\end{equation}

\para{A common reserve.}
Put $e=m-\max_i s_i$ and $R=m-e/2\ge t/4$. The mass transfer in the proof of Lemma~\ref{lem:transfer} used only the triangle inequality. At any $0<\xi\le1/8$, using $r_i\le p_i+s_i$, it gives
\[
                 (1-3t-2\xi)s_i\le(\xi+t)p_i+te/\xi .
\]
Consequently with $u_i=(s_i-22te)_+$,
\begin{equation}\label{eq:trim}
     u_i\le2t p_i+3\sqrt{te p_i},\qquad
     u_i\le R,\qquad \max_{i\in N}u_i\le U_0:=4t\zeta+5\sqrt{te\zeta}.
\end{equation}
For the first inequality take $\xi=\min(1/8,\sqrt{te/p_i})$. At the cap $p_i\le64te$ and the two terms $\xi p_i+te/\xi$ are at most $16te$ together. Use $\xi=1/8$ when $p_i=0$ and a limit when $e=0<p_i$. An empty maximum in this estimate means zero.

\para{A random independent set.}
Put $b_i=\sum_j w_{ij}U_{ij}$, so $\sum b_i=2(b+f)\le2.1b$. Select each vertex of $T$ independently with probability $u_i/R$. For every selected edge mark an endpoint of smaller $b_i$ for deletion. After deleting all marked vertices the remaining set is free. Applying \eqref{eq:load} to it gives
\[
       \sum_{i\in T} b_i u_i
            \le R(H+f)+\frac1R\sum_{ij\in E(T)}\min(b_i,b_j)u_i u_j .
\]
Here \eqref{eq:load} applies to any free set by the proof of that estimate, regardless of the threshold used there.

To bound the deletion cost together with the product term, set $c_i=b_i+t d_i\one_{\{i\in T\}}$ and $c_{ij}=\min(c_i,c_j)$. Then $\sum c_i\le2.1b$, $\sum_{E(T)}c_{ij}^2\le3b^2$, and $\max_i c_i\le1.1b$ since $b_i\le b+f$. Equations \eqref{eq:trim} and \eqref{eq:conflictsum} give
\[
 \begin{split}
 u_i u_j&\le4t^2p_i p_j+21t\sqrt{te}\sqrt{p_i p_j},\\
 \frac8t\sum_{E(T)}c_{ij}u_i u_j&\le96bt\zeta+504b\sqrt{te\zeta}.
 \end{split}
\]
Indeed $e\le t$ and both $\sum c_{ij}p_i p_j$ and $\sum c_{ij}\sqrt{p_i p_j}$ are bounded by $3b\zeta$ and $3b\sqrt\zeta$, respectively, the latter by Cauchy--Schwarz.

In \eqref{eq:basicround} the linear term summed with weights is $2\sum b_i s_i$. Replacing all $s_i$ by $u_i$ in the linear and product terms costs at most
\[
        44te\sum b_i+176Wmte\le400bte .
\]
Inside $T$ the deletion and product costs together are bounded by the preceding $8/t$ estimate, since $c_{ij}\ge\min(b_i,b_j)+t w_{ij}$. The remaining linear and product contributions are at most
\[
        4.2bU_0+16bmU_0+4WU_0^2
          \le 400bt\zeta+30b\sqrt{te\zeta}.
\]
For the last term use $U_0^2\le32t^2\zeta^2+50te\zeta$, $Wt\le3b$, $e\le0.51t$. Thus
\[
 P/D\le M-f+2R(H+f)+500bt\zeta+550b\sqrt{te\zeta}+400bte .
\]
Applying $550b\sqrt{te\zeta}\le f/4+302500(b^2/g)te$ gives
\begin{equation}\label{eq:final4}
     P/D\le M+2mH+(Ct-H)e-f/2,\qquad C=2^{19}b^2/g .
\end{equation}
Since $P\ge M$, $e\le t$ and $2m\le1.02t$, it follows that $(M-C)t\le1.02H$. As $M>3C$, we have $Ct<H$. Multiplying \eqref{eq:final4} by $D$ and maximizing \eqref{eq:profile} proves the bound. Equality requires $e=f=0$. In this case \eqref{eq:trim} implies $s_i=0$ whenever $p_i=0$. Hence every deterministic label is an anchor, and all other labels are free. The equality argument after \eqref{eq:finish} applies verbatim. This completes the proof of Theorem~\ref{thm:four}.

\section{Uniform accuracy without a cut gap}\label{sec:remainder}

The next result removes $g$ altogether. The normalization now uses the full mass test. A three-block partition captures the entire correction on the scale $b^2/W$, even if the graph has many nearly optimal cuts and the best partition need not be induced by a free set.

\begin{thm}[Sharp error order]\label{thm:remainder}
For every finite weighted graph,
\begin{equation}\label{eq:remainder}
       0\le A_\infty-L_3\le 4096\,\frac{b^{5/2}}{W^{3/2}}.
\end{equation}
There are connected weighted graphs on one fixed $29$-vertex support, with $b/W\to0$, for which
\[
                A_\infty-L_3\ge c\,\frac{b^{5/2}}{W^{3/2}}
\]
with $c=1/320$ for all sufficiently large members of the family. In these examples $L_3$ equals the semidefinite maximum cut bound
\[
 \mathrm{SDP}=\max_{\|v_i\|=1}\sum_{ij} w_{ij}\frac{1-\langle v_i,v_j\rangle}{2},
\]
where the vectors are in a common Euclidean space. The same lower bound and equality $L_3=\mathrm{SDP}$ hold on a sequence of connected simple unweighted graphs. The witnessing distances lie in a product of a finite CAT$(0)$ cube complex and a Euclidean plane.
\end{thm}

In particular, assuming \eqref{eq:inputs}, the upper bound applies to $\Gamma_K-L_3$ uniformly in the graph, weights and field. The lower examples are for the geometric relaxation. We do not know that their tables are spectral.

\subsection{How many mass tests are needed?}\label{sec:howmany}

There is a uniform refinement for finite support sizes. Introduce the kernel
\[
             K(x,y)=\min(x,y)-xy,\qquad 0\le x,y\le1 .
\]
It is positive semidefinite since it is the covariance of the indicators $\one_{\{U\le x\}}$ for one uniform random variable $U$. On a finite list of positions $x_i$, write $K_{ij}=K(x_i,x_j)$. Define
\begin{equation}\label{eq:Delta}
 \Delta_h=\sup\{(\alpha^\top y)^2-\alpha^\top K\alpha\}.
\end{equation}
The supremum ranges over all finite lists, all laws $\alpha$ on their indices, and all vectors $y\ge0$ satisfying
\[
           (\nu^\top y)^2\le\nu^\top K\nu
              \quad\text{for all laws $\nu$ on at most $h$ indices}.
\]
In particular $\Delta_\infty=0$.

\begin{thm}[Cost of restricting the mass tests]\label{thm:finite}
Let $h\in\{1,2,\ldots\}\cup\{\infty\}$ and $k=h+2$. For every graph with $b>0$,
\begin{equation}\label{eq:deltaall}
 \frac{W(A_k-L_3)}{b^2}\le\Delta_h+4096\sqrt{b/W}.
\end{equation}
The limiting constant is exact. For each fixed finite $h$,
\begin{equation}\label{eq:deltaexact}
 \limsup_{0<b/W\to0}\frac{W(A_k-A_\infty)}{b^2}
 =\limsup_{0<b/W\to0}\frac{W(A_k-L_3)}{b^2}
 =\Delta_h .
\end{equation}
The lower bounds already hold on weighted books, unions of triangles with one common edge. The four-label constant is $\Delta_2=0.02068705\ldots$ with an exact expression in Theorem~\ref{thm:fourmass}. Moreover,
\[
        \Delta_1=\frac1{2(\exp(2)-1)},\qquad
        \Delta_h\le\frac1{12h^2},\qquad
        \lim_{h\to\infty} h^2\Delta_h=\frac1{12}.
\]
\end{thm}

We prove \eqref{eq:deltaall} here. This also proves the upper bound in Theorem~\ref{thm:remainder}. Section~\ref{sec:books} gives the one-dimensional argument and matching books. Appendix~\ref{sec:fourmass} treats $\Delta_2$.

\subsection{Replacing the table by a random tree}

We use Wang et al.'s two-tree theorem \cite[Theorem 4, pp.~9--10]{Wang} only for a single tree. For any tree distance table its weighted score is at most $L_3$ times its full mass bound $C_\infty$. This is a metric inequality independent of tensor rank. We replace each label at random by a point of one common tree. A distribution on uncut edges determines the branch lengths of the tree. The randomization compensates for short distances between nearby branches.

Write $\lambda=b/W$. For $\lambda\ge1/17$ the estimate follows from $A_k-L_3\le b$. For $2^{-20}\le\lambda<1/17$ we cannot assume four-site tests when $k=3$. Use \eqref{eq:isolated} through \eqref{eq:t20}, which require only Ptolemy and three-site tests and do not use $H$ or $g$. For $P>M$ they give $t\le1/5$ and $P/D-M\le\alpha b-(1-\alpha)f\le\alpha b$, whence
\[
 P-M\le -Mt^2+\frac{2t}{1-2t}b\le\frac{25b^2}{9M}<3b^2/W
\]
by maximizing the quadratic with $2/(1-2t)\le10/3$. This suffices since $4096\sqrt\lambda\ge4$.

Henceforth let $0<\lambda<2^{-20}$ and $P>M$. Use the notation of Section~\ref{sec:diameter}. The derivation through Lemma~\ref{lem:rough} used only three-site mass tests. In particular $0<t\le3\lambda$, $f+\sum wE\le3tb$ and $s_i\le1.5t\sqrt{r_i}$. Use the positions $x_i$ in the kernel $K$. Assign the mass $w_{ij}U_{ij}/(b+f)$ of each edge to the endpoint of larger $r$, breaking ties arbitrarily. This defines a law $\alpha$. Write
\[
           J=\alpha^\top K\alpha,\qquad m_0=\alpha^\top s/t .
\]

\begin{lem}\label{lem:projection}
We have $m_0^2-J\le\Delta_h+3\sqrt t$.
\end{lem}
\begin{proof}
For a law $\nu$ on at most $h$ labels, combine it with the two anchors as in \eqref{eq:joint}, which is valid for this support. Since $d_{ij}\ge|x_i-x_j|$,
\[
        \bar x(1-\bar x)-\tfrac12\nu^\top d\nu\le\nu^\top K\nu .
\]
If $\bar s\ge\theta$, take $z=\theta/(2\bar s)$ to obtain
\[
 (\bar s/t)^2\le D^{-1}(\bar s+\nu^\top K\nu)\le\nu^\top K\nu+2t .
\]
For $\bar s<\theta$ the final inequality follows from $\theta=t^2/D$. Consequently $y_i=(s_i/t-\sqrt{2t})_+$ is admissible in \eqref{eq:Delta}. To see this apply the last estimate after restricting $\nu$ to the positive coordinates of $y$ and renormalizing, then use entrywise nonnegativity of $K$. Since $m_0\le1$, subtracting $\sqrt{2t}$ costs at most $3\sqrt t$ in the square of the mean.
\end{proof}

\begin{lem}\label{lem:tree}
Define a tree on the unit interval with a separate branch for each $i$ with $r_i\ge\lambda$. Attach its branch at $x'_i$ with length $s_i'$, where
\[
             s_i'=\lambda(K\alpha)_i,\qquad
             x_i'=s_i'+(1-2s_i')v_i .
\]
The table $T$ on these tips and the two interval endpoints satisfies
\[
                C_\infty(T)\le1+\frac{\lambda^2 J}{1-10\sqrt\lambda}.
\]
\end{lem}
\begin{proof}
The formulas for $s_i',x_i'$ apply to all labels, including the anchors, and $s_i'\le\lambda r_i$. On the retained labels
\[
 |x_i'-x_i|\le s_i'+s_i\le5\sqrt\lambda\,r_i .
\]
Thus $K(x_i',x_j')\ge(1-10\sqrt\lambda)K_{ij}$, by its product formula. For a law $\nu$ on the tips and endpoints use $T_{ij}\le|x_i'-x_j'|+s_i'+s_j'$ and $\bar x'(1-\bar x')\le1/4$. Then
\[
 2\nu^\top T\nu\le1-4(1-10\sqrt\lambda)\nu^\top K\nu+4\lambda\nu^\top K\alpha .
\]
Cauchy--Schwarz for $K$ and completing the square give the bound.
\end{proof}

Keep the tip with probability $1-z_i$, where
\[
 z_i=\begin{cases}
       1 & r_i<\lambda,\\
       \min(1,10\sqrt{s_i/r_i}+5\lambda)&r_i\ge\lambda .
     \end{cases}
\]
Otherwise send the label to endpoint $1$ with probability $v_i$ and to endpoint $0$ with probability $1-v_i$. Choices are independent across labels. Let $\widehat T_{ij}$ be the random distance. Each outcome satisfies the bound of Lemma~\ref{lem:tree}, since repetitions of the endpoints just merge masses.

\begin{lem}\label{lem:treecost}
The score of this random tree satisfies
\[
        P/D\le\E P(\widehat T)+2(b+f)(t m_0-\lambda J)+200 b\lambda^{3/2}.
\]
\end{lem}
\begin{proof}
For a fixed edge $ij$, if neither tip is kept the conditional expected distance is $V_{ij}$. With just the first kept it is $V_{ij}+2s_i'U_{ij}$. With both kept the distance is
\[
 V_{ij}+2(s_i'+s_j')U_{ij}+(4V_{ij}-2)s_i's_j'-2K(x_i',x_j')
\]
by expansion of $|x_i'-x_j'|+s_i'+s_j'$. We have
\[
             2(1-z_i)(1-z_j)K(x_i',x_j')\le E_{ij}.
\]
Indeed if both can be kept set $\eta=\max(s_i/r_i,s_j/r_j)\le4.5\sqrt\lambda<1/100$. Then $K(x_i',x_j')\le(1+\eta+\lambda)^2 K_{ij}$, and
\[
 (1-10\sqrt\eta-5\lambda)(1+\eta+\lambda)^2\le 1-4\sqrt\eta.
\]
Apply Lemma~\ref{lem:compare} and $Q_{ij}-|x_i-x_j|=2K_{ij}$. If either label cannot be kept, Ptolemy suffices.

On each edge let $i$ be the endpoint assigned its mass in $\alpha$. Comparing the four outcomes with \eqref{eq:basicround} gives
\begin{equation}\label{eq:treeerror}
 d_{ij}-\E\widehat T_{ij}\le
  2(s_i-s_i'+z_i s_i'+s_j)U_{ij}+4s_i s_j+2s_i's_j'.
\end{equation}
The terms $2(s_i-s_i')U_{ij}$ give the displayed main term of the lemma after summation. For the errors, $z_i s_i'\le22\lambda^{3/2}$ by $s_i'\le\lambda r_i$ and $s_i\le4.5\lambda\sqrt{r_i}$. If $r_j<\lambda$ then $2s_j\le9\lambda^{3/2}$. Otherwise $r_j U_{ij}\le 2K_{ij}$, since on opposite shores $U_{ij}\le2r_i$ and on the same shore $2K_{ij}\ge r_j$. Hence
\[
                  2s_j U_{ij}\le13\sqrt\lambda\,E_{ij}
\]
by Lemma~\ref{lem:compare}. Finally, the proof of Lemma~\ref{lem:rough} gives $\sum w s_i s_j\le10t^2 b$. We have $\sum w s_i's_j'\le5\lambda^2 b$ from $r_i\le U_{ij}+s_i$, $s_i\le t$ and $Wt\le3b$. Using $f+\sum w E\le9\lambda b$, the sum of all errors is bounded by
\[
   \big[53(1+9\lambda)+13\cdot9+370\sqrt\lambda\big]b\lambda^{3/2}
             \le200b\lambda^{3/2}.
\]
\end{proof}

By the tree theorem, Lemmas~\ref{lem:tree} and \ref{lem:treecost} give
\begin{align*}
 P-L_3
 &\le -L_3t^2+\frac{D L_3\lambda^2J}{1-10\sqrt\lambda}
                 +2D(b+f)(t m_0-\lambda J)+200 b\lambda^{3/2}\\
 &\le -Wt^2+2bt m_0-b\lambda J+225 b\lambda^{3/2}\\
 &\le b\lambda(m_0^2-J+225\sqrt\lambda).
\end{align*}
For the second line use $M\le L_3\le W$, $J,m_0\le1$, $t\le3\lambda$, $f\le9\lambda b$ and $(1-10\sqrt\lambda)^{-1}\le1+11\sqrt\lambda$. Apply Lemma~\ref{lem:projection} to get \eqref{eq:deltaall}.

\subsection{Why the exponent is sharp}

The construction uses a second graph on the labels near the midpoint. Its edges, together with diagonal mass, give a positive semidefinite matrix, so averaging a triangle metric over those edges gives no advantage over independent sampling. A cubical CAT$(0)$ metric gives a strict advantage. The factor $\sqrt{b/W}$ arises from the radius available at the midpoint.

\begin{lem}\label{lem:middle}
There exist a finite CAT$(0)$ cube complex with points $u_1,\ldots,u_n$ at distance one from a point $o$, and a symmetric entrywise nonnegative positive semidefinite matrix $A$ of total sum one with all row sums positive, such that, for $d^0_{ij}=d(u_i,u_j)$,
\[
       e:=\sum_{i,j} A_{ij}d^0_{ij}
                   >q:=\max_{\nu\text{ probability}}\nu^\top d^0\nu .
\]
\end{lem}
\begin{proof}
For a simple graph $C$ on $n$ vertices take the union of the coordinate cubes $[0,1]^S$ for independent sets $S$ of $C$, with omitted coordinates zero, and use the intrinsic length metric. This complex contracts to the origin. At the vertex corresponding to an independent set $S$, the link is the join of a simplex of deletions with the independence complex on possible additions. It is flag, so the complex is CAT$(0)$ by Gromov's link condition \cite[II.5.20]{BH} and the Cartan--Hadamard theorem.

Use the origin and the coordinate unit vectors. Two distinct vectors have distance $\sqrt2$ on a nonedge, since they share a square, and distance $2$ on an edge. In the latter case projection onto their coordinates maps the complex into the union of the two axes and cannot increase path length. 

We use the Schläfli graph \cite{Schlafli}, with the following elementary description. On $\mathbb F_2^6$ take
\[
 Q(x)=\sum_{i=1}^3 N(x^{(i)}),\qquad
 \beta(u,x)=Q(u+x)-Q(u)-Q(x).
\]
Here $x^{(1)},x^{(2)},x^{(3)}\in\mathbb F_2^2$ are the three coordinate pairs and $N(a,b)=a^2+ab+b^2$ is one on every nonzero pair. Use the nonzero vectors with $Q=0$, joining $u,v$ when $\beta(u,v)=1$. The polar form $\beta$ is nondegenerate and $\sum_x(-1)^{Q(x)}=(-2)^3=-8$. Translation by $u$ thus gives
\[
     \sum_{Q(x)=0}(-1)^{\beta(u,x)}=32\one_{\{u=0\}}-4(-1)^{Q(u)}.
\]
Consequently there are $27$ vertices, each of degree $16$. For distinct $u,v$, expanding the two neighbor indicators using this identity gives $10$ common neighbors if adjacent and $8$ otherwise. Hence the adjacency matrix $B$ satisfies
\[
                   B^2=8I+2B+8\one\one^\top,
\]
with eigenvalues off the constants in $\{4,-2\}$. A clique of size $k$ has pairing matrix $\one\one^\top-I$ over $\mathbb F_2$, of rank at least $k-1$ and at most $6$. A clique of size $7$ would span the whole space and its vector sum would pair to zero with every member, hence vanish. Yet $Q$ of that sum is $\binom72=1$ in $\mathbb F_2$. Thus all cliques have size at most six.

Take $A=(B+2I)/(27\cdot18)$, giving $e=16/9$. For any law $\nu$, write $z=\|\nu\|^2$. Projection off the constants and the clique bound give respectively
\[
        \nu^\top B\nu\le 4/9+4z,\qquad \nu^\top B\nu\le5/6 .
\]
The second is the Motzkin--Straus bound \cite{MS}. In a maximizing law of smallest support two nonadjacent support vertices could be merged onto the better of the two without decrease. On a clique use Cauchy--Schwarz. Now
\[
  \nu^\top d^0\nu\le\sqrt2(1-z)+(2-\sqrt2)\min(4/9+4z,5/6).
\]
The right side peaks at $z=7/72$. Therefore
\[
              q\le\frac{120+5\sqrt2}{72},\qquad
              e-q\ge\frac{8-5\sqrt2}{72}>0 .
\]
\end{proof}

\begin{cor}[A small geometric obstruction]\label{cor:schlafli}
On the unweighted $27$-vertex Schläfli graph $C$,
\[
              A_\infty(C)\ge\frac{216\cdot72}{120+5\sqrt2}>
                 \frac{243}{2}=\mathrm{SDP}(C)=L_3(C).
\]
\end{cor}
\begin{proof}
Scale the preceding metric by $1/(2q)$. Every one of the $216$ edges has scaled length $1/q$. Conversely, for unit vectors with Gram matrix $X$ the semidefinite objective is $108-\operatorname{tr}(BX)/4$. Use $B\succeq-2I$ and $\operatorname{tr}(X)=27$.

Each vertex has one zero coordinate pair and two nonzero pairs. Partition by the position of the zero pair. Between two distinct groups, adjacency means that the entries in the one common nonzero position are different. Hence each vertex has six neighbors in each of the other two groups. The three crossing weights are $54,54,54$, giving $U(54,54,54)=243/2$. This proves both equalities since $L_3\le\mathrm{SDP}$ as explained in Section~\ref{sec:examples}.
\end{proof}

This gives a negative answer to the first geometric comparison suggested by Tomar \cite[Section 10.2, pp.~57--58]{Tomar}. It shows that CAT$(0)$ realization and the quadratic tests alone do not imply the spectral SDP conjecture \cite[Problem 8.1, p.~147]{Zhou}. Tomar's comparison for distances of negative type \cite[Theorem 8.18, p.~35]{Tomar} is consistent with this obstruction. The example gives no conclusion for actual spectral points.

\para{Relation to the companion paper.}
The Schläfli example and its two-distance table are shared with \cite{LongEdges}, which gives a two-dimensional cone realization and develops the expander problem. Both descriptions use the same strongly regular graph with parameters $(27,16,10,8)$, unique by Seidel \cite{Schlafli}. Here we also identify an optimal three-block partition and use the table to obtain a sharp error rate arbitrarily close to bipartiteness. The proofs are independent of the companion paper.

\subsection{Moving the obstruction close to a maximum cut}

Write $m=A\one$ and take the following graph depending on $L\to\infty$.
\begin{itemize}
\item Join the anchors by an edge of weight $L$.
\item Join each middle vertex $i$ to each anchor by an edge of weight $m_i$.
\item On distinct middle vertices use weights $w_{ij}=A_{ij}/L$, counting each unordered edge once.
\end{itemize}
Then $W=L+2+O(L^{-1})$ and $M=L+1+O(L^{-1})$. We claim
\begin{equation}\label{eq:Lexact}
                         L_3=\mathrm{SDP}=K:=L+1+1/(4L).
\end{equation}
Putting all middle labels in the third block attains this. Conversely take any three-block placement with a triangle metric $\rho$ of mass budget at most one. The difference $A-mm^\top$ is positive semidefinite by Cauchy--Schwarz for $A$, and has zero row sums. Thus
\[
                    \sum_{i,j}A_{ij}\rho_{ij}\le\sum_{i,j}m_i m_j\rho_{ij}
\]
on the middle labels, since every triangle metric is a nonnegative sum of cuts and each cut has nonpositive pairing with $A-mm^\top$. Making this replacement in the score gives exactly $2K\mu^\top\rho\mu$ for masses $L/(2L+1)$ at each anchor and $m_i/(2L+1)$ at each middle vertex. This is at most $K$, so the three-site realization in Section~\ref{sec:threeboundary} proves $L_3=K$.

The same argument applies to any SDP table $\rho_{ij}=(1-\langle v_i,v_j\rangle)/2$. Its pairing with $A-mm^\top$ is nonpositive by positive semidefiniteness of the Gram matrix, and $2\mu^\top\rho\mu=1-\|\sum\mu_i v_i\|^2\le1$. Thus $\mathrm{SDP}\le K$. Conversely, with $s=1/(2L)$ give the anchors unit vectors $(\pm\sqrt{1-s^2},-s)$ and the middle labels $(0,1)$. The score is $K$, proving \eqref{eq:Lexact}.

Now put
\[
 r=\frac{49}{100\sqrt L},\qquad a=\sqrt{1-2qr},\qquad
 t=\frac a{2L},\qquad D=1-t^2,\qquad R=\frac{1+at}{2}.
\]
In the product of the cube complex scaled by $r$ and $\R^2$, take anchors $(o,\pm D/2,0)$ and middle labels $(u_i,0,\sqrt{R^2-D^2/4-r^2})$. The radicand is positive for large $L$ since $L(R^2-D^2/4)\to1/4$. All middle labels have distance $R$ to either anchor. With total middle mass $z$, the mass test is at most
\[
    D(1-z)^2+4Rz(1-z)+2qr z^2=1-\bigl(t-(a+t)z\bigr)^2 .
\]
The score of this feasible table is
\[
          LD+2R+\frac{er}{2L}=K+\frac{(e-q)r}{2L}.
\]
The support is fixed and connected. Since $b\to1$ and $W/L\to1$,
\[
       \liminf_{L\to\infty}\frac{W^{3/2}(A_\infty-L_3)}{b^{5/2}}
          \ge\frac{49(e-q)}{200}\ge\frac{49(8-5\sqrt2)}{14400}>\frac1{320}.
\]
This proves the weighted lower bound.

\begin{ex}[A finite witness]\label{ex:29}
Set $L=64$. Each of the $54$ spokes weighs $1/27$ and each of the $216$ middle edges weighs $1/31104$. Here $W=66+1/144$ and $M\ge65$, so $M/W>98\%$. The three-block value is $65+1/256$. In the placement use $q_*=53/30>q$ instead of $q$, $a=9/10$ and $r=57/1060$. Then $a^2=1-2q_*r$, $R^2-D^2/4>r^2$ and the same mass bound holds. The score exceeds $L_3$ by precisely
\[
                     \frac{(16/9-53/30)r}{128}=\frac{19}{4070400}.
\]
\end{ex}

\subsection{A simple unweighted lift}

We use the consistent representatives argument of Wang et al. \cite[Proposition 7, p.~11]{Wang}. We give the coupling explicitly to ensure no sparsification error at the scale in Theorem~\ref{thm:remainder}.

Let $L$ be a positive integer and $N=162L$. Replace each anchor by an independent set of $N$ vertices. Tag the first set equally by $c\in\mathbb F_3$ and the second equally by $v=(v_0,v')\in\mathbb F_3\times\mathbb F_3^3$. Join these two sets completely. Index the $27$ middle vertices arbitrarily by $i\in\mathbb F_3^3$, and replace each by the $18$ vertices
\[
                 (t,c,u)\in\{0,1\}\times\mathbb F_3\times\mathbb F_3.
\]
Join such a vertex to first-anchor vertices tagged $c$, and to second-anchor vertices tagged $v$ with $u=v_0+i\cdot v'$. For every middle edge $ij$ join copies precisely when their $t,c$ agree. This graph is simple and connected. The three kinds of edge counts per original pair are
\[
                N^2,\qquad 6N,\qquad 54.
\]
Thus every original weight has been multiplied by $S=26244L$ in the counts.

Choose one representative from each anchor set independently and uniformly, with tags $c,v$. Choose one independent fair bit $t$. Use the middle representative $(t,c,v_0+i\cdot v')$ at $i$. For every original edge the selected pair is uniform among the edges above it. For the middle pairs this uses linear independence of the forms $v_0+i\cdot v'$ and $v_0+j\cdot v'$ when $i\ne j$.

Consequently the cut value, the SDP value and $A_\infty$ of the lift equal $S$ times the corresponding original values. For the upper bounds restrict any feasible placement to the random representatives and average, and for the lower bounds use the original placement on whole sets of copies. The same argument applies to $L_3$ by using an optimizing triangle table for a fixed partition, which is a tree metric as in Section~\ref{sec:examples}. The tree theorem bounds its score on each sample. Thus $W,b$ and the separation all scale by $S$, proving Theorem~\ref{thm:remainder}.

\section{Books and a one-dimensional approximation problem}\label{sec:books}

We prove the remaining assertions of Theorem~\ref{thm:finite}, deferring the evaluation of $\Delta_2$ to Appendix~\ref{sec:fourmass}. The constant $\Delta_h$ comes from approximating a distribution function by a step function with at most $h$ jumps. Both the support and the coefficients in \eqref{eq:Delta} may vary.

\subsection{An equivalent variational formula}

For a signed measure $\sigma$ on $[0,1]$ write $\|\sigma\|_K^2=\iint K(x,y)\,d\sigma(x)\,d\sigma(y)$. For finite measures on a list of positions we also use matrix notation. If $F_\sigma$ is its cumulative distribution function, the covariance representation gives
\begin{equation}\label{eq:variance}
             \|\sigma\|_K^2=\min_{a\in\R}\int_0^1(F_\sigma(x)-a)^2\,dx.
\end{equation}

\begin{lem}\label{lem:variational}
For finite $h$, $\Delta_h$ is the supremum of all $c\ge0$ for which there is a finitely supported probability $\alpha$ on $(0,1)$ such that
\begin{equation}\label{eq:step}
     \|\alpha-\xi\|_K^2\ge c\,(2|\xi|-1)
\end{equation}
for every nonnegative measure $\xi$ supported on at most $h$ points of $\operatorname{supp}\alpha$. Here $|\xi|$ denotes its total mass.
\end{lem}
\begin{proof}
For fixed positions and admissible $y$, maximize \eqref{eq:Delta} over $\alpha$. Suppose the maximum $c$ is positive. Write $m=\alpha^\top y$, $J=\alpha^\top K\alpha$, so $m^2=J+c$. Varying mass between any two positive coordinates at the maximum gives
\begin{equation}\label{eq:sig}
              m y_i=(K\alpha)_i+c\qquad(\alpha_i>0).
\end{equation}
The constant follows by averaging over $\alpha$. Endpoints cannot occur in this support since there $y_i=0$. Repeated positions on the support have the same $y_i$ and can be merged. On this list, admissibility implies
\[
            2m\,\xi^\top y-m^2\le(\xi^\top y)^2\le\xi^\top K\xi .
\]
Substitution gives \eqref{eq:step}. Conversely, given \eqref{eq:step} with $c>0$, use $m=\sqrt{J+c}$ and define $y_i$ by \eqref{eq:sig} on the support. Then $\alpha^\top y=m$. Apply the rearranged inequality $2m\,\xi^\top y-m^2\le\xi^\top K\xi$ to every nonnegative multiple of an $h$-point law. This is equivalent to admissibility. These arguments suffice since zero is admissible in both optimizations.
\end{proof}

\subsection{Sharp bounds as the support grows}

Take $\alpha$ as in Lemma~\ref{lem:variational} and set $F=F_\alpha$. For $U$ uniform on $(0,1)$ let $\xi$ put mass $1/h$ at each quantile of $\alpha$ of level $(j+U)/h$, $0\le j<h$. For fixed $x$ we have, almost surely,
\[
 h(F_\xi(x)-F(x))=\lfloor hF(x)+1-U\rfloor-hF(x).
\]
Subtracting $1/2-U$ makes the right side uniform on $[-1/2,1/2]$. Since \eqref{eq:variance} permits the same shift at every $x$, we obtain
\[
                  c\le\E\|\alpha-\xi\|_K^2\le1/(12h^2).
\]

For the reverse asymptotic bound put $\beta=1/[2(h+1)]$. Take $\alpha_n$ uniform on $n$ equally spaced midpoints of subintervals partitioning $[\beta,1-\beta]$. Its distribution function differs by at most $1/n$ from the uniform law's distribution function on that interval. There the latter is affine, increasing from zero to one. Its squared integral error against any function constant on at most $h+1$ consecutive intervals is at least
\[
                R_h=\frac{1-2\beta}{12(h+1)^2}.
\]
Indeed the best constant on a subinterval of length $l$ is the midpoint value, with integrated error $l^3/[12(1-2\beta)^2]$. Sum and use convexity. For any $\xi$ allowed in \eqref{eq:step}, $F_\xi+a$ is such a step function on the interval. On the two exterior intervals the squared errors contribute $\beta[a^2+(1-|\xi|-a)^2]$. By the triangle inequality in $L^2$ and \eqref{eq:variance},
\[
 \|\alpha_n-\xi\|_K^2\ge
     (\sqrt{R_h}-1/n)_+^2+\tfrac\beta2(1-|\xi|)^2.
\]
This is at least $c_n(2|\xi|-1)$ for the nonnegative solution of $c_n+2c_n^2/\beta=(\sqrt{R_h}-1/n)_+^2$, by completing the square in $|\xi|$. Taking $n\to\infty$ and then $h\to\infty$ proves $h^2\Delta_h\to1/12$.

\subsection{The three-label constant}

For $h=1$ the greatest possible $y$ is $a(x)=\sqrt{x(1-x)}$. Put
\[
 z=\frac1{1+\exp(2)},\quad m=\frac{a(z)}{1-2z},\quad c=\frac{z}{2(1-2z)}.
\]
On $[z,1-z]$ take the measure $\tau$ with density $m/(4a(x)^3)$ and zero density elsewhere. It is a probability since $a''=-1/(4a^3)$ and $m a'(z)=1/2$. Its potential $u(x)=\int K(x,r)\,d\tau(r)$ is $m a(x)-c$ on $[z,1-z]$ and follows the two tangent lines to the endpoints $(0,0),(1,0)$ elsewhere. This follows by matching second derivatives and boundary values. Thus $u\ge ma-c$ everywhere. Integration gives
\[
             \int a\,d\tau=\frac m2\log\frac{1-z}{z}=m,\qquad
             \|\tau\|_K^2=m^2-c .
\]
For every probability $\alpha$, Cauchy--Schwarz first for the kernel and then in two dimensions gives
\[
        m\int a\,d\alpha\le\|\alpha\|_K\sqrt{m^2-c}+c
                              \le m\sqrt{\|\alpha\|_K^2+c}.
\]
Equality holds for $\tau$, which can be approximated by finite probabilities since $a,K$ are continuous. This proves the asserted value of $\Delta_1$.

\subsection{The matching books}

Fix a finite law $\alpha$ with positive masses on $0<x_1<\cdots<x_n<1$ satisfying \eqref{eq:step} for $c>0$. Take $m,y,J$ from its converse proof, and put
\[
 p=\sum_i\alpha_i x_i,\qquad
 g_i=\sum_{j<i}\alpha_j-\sum_{j>i}\alpha_j,\qquad
 a=1+(p-1/2)/L,\qquad b_0=1-(p-1/2)/L .
\]
For $L\to\infty$ construct a book with spine $AB$ of weight $L$. Give the two arms of page $i$ weights
\[
      w_{Ai}=\alpha_i\left(a+\frac{a b_0}{2L}g_i\right),\qquad
      w_{Bi}=\alpha_i\left(b_0-\frac{a b_0}{2L}g_i\right).
\]
All weights are positive eventually, $W=L+2$ and $b=1+O(L^{-1})$.

\para{Full mass tests.}
For any distance table $\rho$ with $C_\infty(\rho)\le1$, the terms involving $g_i$ in the score are bounded by
\[
  \frac{a b_0}{2L}\sum_{i<j}\alpha_i\alpha_j
      (\rho_{Aj}-\rho_{Bj}-\rho_{Ai}+\rho_{Bi})
   \ \le\ \frac{a b_0}{L}\sum_{i<j}\alpha_i\alpha_j\rho_{ij}.
\]
With this replacement the weights on all pairs are $4K_L\mu_i\mu_j$, where $\mu$ is proportional to $(La,Lb_0,a b_0\alpha)$ and
\[
 K_L=\frac{(L(a+b_0)+a b_0)^2}{4L a b_0}
     = L+1+\frac{1/4+(p-1/2)^2}{L}+O(L^{-2}).
\]
Hence $A_\infty\le K_L$. This is compatible with the exact weighted book calculation in \cite[Corollary 6(ii) and Section 6.4]{Wang}.

\para{Restricted mass tests.}
Put $A$ at $0$ and $B$ at $1$ on a unit interval. At $x_i$ attach a branch of length $s_i=m y_i/L$ and place page $i$ at its tip. Multiply the resulting tree distances by $D=(1+m^2/L^2)^{-1}$. With total page mass $z$ and conditional law $\nu$ on the pages, the unscaled test is at most
\[
 1-4z^2\nu^\top K\nu+4z\,\nu^\top s .
\]
This follows by bounding the horizontal contribution by $4\bar x(1-\bar x)-4z^2\nu^\top K\nu$, where $\bar x$ includes the anchors. If both anchors occur and the support size is at most $h+2$, admissibility of $y$ makes this at most $1+m^2/L^2$. With at most one anchor, the horizontal coordinates lie in an interval of fixed length less than one. The mass test for a line is at most the length of the interval, by integration of threshold cuts. The branch contribution is $O(1/L)$, so these tests also pass for large $L$.

Since $\sum\alpha_i g_i x_i=\sum_{i<j}\alpha_i\alpha_j(x_j-x_i)=p(1-p)-J$, the score of the scaled tree is
\begin{align*}
 P&=D\left[L+1+
       \frac{2m^2+2(p-1/2)^2+a b_0(p(1-p)-J)}{L}\right]\\
  &=K_L+c/L+O(L^{-2}).
\end{align*}
Thus $\liminf W(A_k-A_\infty)/b^2\ge c$. Taking the supremum over \eqref{eq:step} and using \eqref{eq:deltaall} proves \eqref{eq:deltaexact}.

\section{What Ptolemy misses without a cut gap}\label{sec:support}

We continue to allow arbitrarily small cut gaps. In the CAT$(0)$ problem, Theorem~\ref{thm:cat95} gives
\[
       A_4-M\le\frac{b^2}{4(W-2b)}\qquad(M\ge19W/20).
\]
A triangle with weights $W-2b,b,b$ attains this bound. What can one recover from Ptolemy, even allowing \emph{every} quadratic mass test?

\begin{thm}[Support hierarchy]\label{thm:support}
For $k\in\{3,4,\ldots\}\cup\{\infty\}$ put $h=k-2$. Define
\[
 T_h=\frac{2\lfloor h/2\rfloor}{2-\sqrt2}+(h\bmod 2),
 \qquad \gamma_h=\frac{1-1/T_h}{\sqrt2},\qquad T_\infty=\infty .
\]
Over all finite weighted graphs,
\begin{equation}\label{eq:support}
                \limsup_{0<b/W\to0}\frac{W(B_k-M)}{b^2}=1-\gamma_h .
\end{equation}
One graph sequence realizes all the limits, with a choice of table for each $k$.
\end{thm}

For $k=3,4,\infty$ the constants are respectively $1,1/2,1-1/\sqrt2$. Thus the limiting coefficient for the full Ptolemy--Zhou bound is strictly greater than $1/4$. This is a separation of relaxations. It gives no counterexample for tensor exponents.

\subsection{An interior set must contain edges}

Work along any sequence with $0<b/W\to0$, and with feasible scores $P>M$. Use Section~\ref{sec:diameter} through Lemma~\ref{lem:rough}. Only three-site mass tests were used there. In particular $0<t\le3b/W$, $f+\sum wE\le3tb$. With $y_i=s_i/t$, the identity \eqref{eq:basicround} and the product estimate in that lemma give
\begin{equation}\label{eq:Pbound}
 P-M\le-Mt^2+2t\sum w_{ij}(y_i+y_j)U_{ij}+O(t^2 b).
\end{equation}

Fix $0<\delta<1/2$ and put $J=\{i:r'_i\ge\delta\}$. For sets $S,T$ use the ordered sum $A(S,T)=b^{-1}\sum_{i\in S,j\in T} w_{ij}$. Since $U_{ij}\ge\delta$ on edges incident to $J$, we have $A(J,J)=O_\delta(1)$. If $z$ is supported on $J$ with $|z_i|\le1$, both $v\pm\delta z$ are valid probabilities. Averaging their expected cut values gives
\begin{equation}\label{eq:psd}
             b^{-1}\sum_{i,j} w_{ij} z_i z_j\ge-f/(b\delta^2)=-o(1).
\end{equation}
Consequently, uniformly over $S\subset J$,
\begin{equation}\label{eq:bin}
                 A(S,S)=o(1)\quad\Longrightarrow\quad A(S,J)=o(1).
\end{equation}
Indeed take $z=\one_S-\xi\one_J$ and let first $b/W$ and then $\xi>0$ tend to zero.

Write $c=\sqrt{1-\gamma_h}$ and fix $\eps>0$. We claim
\begin{equation}\label{eq:bad}
          B=\{i\in J:y_i>c/2+\eps\}\qquad\Longrightarrow\qquad A(B,J)=o(1).
\end{equation}
Suppose otherwise. Pass to a subsequence on which $A(B,J)$ is bounded below by a positive constant. Partition $B$ by $x_i$ into intervals of length at most $\eta$, small in terms of $\delta,\eps$. Some part $S$ has $A(S,J)$ bounded away from zero, hence also $A(S,S)$ by \eqref{eq:bin}. Take $x_0$ in the occupied interval and put $Q_0=2x_0(1-x_0)$, bounded below in terms of $\delta$. Sample an oriented internal edge $ij$ proportionally to weight. Each endpoint has the same law $\mu$ on $S$. Call an internal edge good if
\[
                          d_{ij}\ge Q_0-3\eta .
\]
All but $o(b)$ internal weight is good, since $Q_{ij}\ge Q_0-2\eta$ and $\sum wE\le3tb$.

\subsection{Using the edge test twice}

For each good $ij$, all but $o(1)$ of the $\mu$-mass of labels $l$ satisfy
\begin{equation}\label{eq:twice}
                 2d_{il}d_{jl}\ge(Q_0-3\eta)^2-4\eta .
\end{equation}
Indeed partition the violating labels by $(d_{il},d_{jl})$ into squares of side $\eta$. If two in one square, $l,l'$, formed a good edge, Ptolemy would give
\[
 (Q_0-3\eta)^2\le d_{ij}d_{ll'}
          \le d_{il}d_{jl'}+d_{il'}d_{jl}\le 2d_{il}d_{jl}+2\eta ,
\]
a contradiction. Every square therefore has internal weight $o(b)$ and hence $\mu$-mass $o(1)$ by \eqref{eq:bin}. The number of squares is bounded for fixed $\eta$, and the estimates are uniform in $ij$. Averaging \eqref{eq:twice} by the arithmetic-geometric mean inequality over $l$ and over the edge gives
\begin{equation}\label{eq:mid}
                    \mu^\top d\mu\ge Q_0/\sqrt2-O_\delta(\eta)-o(1).
\end{equation}

When $h=\infty$ take $\nu=\mu$. Otherwise draw $\lfloor h/2\rfloor$ independent oriented internal edges and, for odd $h$, one independent extra label of law $\mu$. Give each paired endpoint mass $1/[(2-\sqrt2)T_h]$, and the extra label mass $1/T_h$. Merge repetitions. Between different draws the expected distance satisfies \eqref{eq:mid}. Within a pair it is at least $Q_0-3\eta-o(1)$. Summing, there is a realization $\nu$ on at most $h$ labels with
\begin{equation}\label{eq:nu}
                  \nu^\top d\nu\ge Q_0\gamma_h-O_\delta(\eta)-o(1).
\end{equation}
Indeed in units of $Q_0/\sqrt2$, a pair of masses $r,r$ costs $2(2-\sqrt2)r^2$ relative to a constant table of ones, and the singleton costs its squared mass. The total cost is $1/T_h$. The estimate also holds for $h=1$.

Use this $\nu$ with the two anchors. Equation \eqref{eq:joint} remains valid because the support has size at most $k$. With bars denoting $\nu$-means, take $z=t/(2D\bar y)$, which lies in $[0,1/2]$ eventually. We get
\[
 (c/2+\eps)^2<\bar y^2\le D^{-1}
 \left(\bar s+\bar x(1-\bar x)-\tfrac12\nu^\top d\nu\right)
 \le c^2 Q_0/2+O_\delta(\eta)+o(1).
\]
Since $Q_0\le1/2$, choosing $\eta$ sufficiently small proves \eqref{eq:bad}.

Outside $J$ we have $y_i\le\sqrt{(2/D)(2\delta+2\theta)}$ by \eqref{eq:basic} and Lemma~\ref{lem:rough}. Everywhere $y_i\le 1/[2(1-t)]$. Since $c>1/2$, we can fix $\delta$ so small that an edge leaving $J$ or outside it has $y_i+y_j\le c$ eventually. On edges within $J$ we have $y_i+y_j\le c+2\eps$ except on $o(b)$ weight. Thus \eqref{eq:Pbound} gives, on letting $\eps\downarrow0$,
\[
       P-M\le -Mt^2+(2c+o(1))tb\le(c^2+o(1))b^2/M .
\]
This proves the upper bound in \eqref{eq:support}.

\subsection{An edge and a high-girth graph}

Let $L$ tend to infinity through positive integers. Take one edge of weight $L$ between two anchors, and a disjoint simple graph of total weight 1 on the remaining labels, called middle labels. Require arbitrarily large prescribed girth and maximum cut $1/2+o(1/L)$ on this second graph.

For existence, fix $L$, girth target $g_0$ and $\epsilon=L^{-2}$. Use the random graph on $n$ vertices with independent edge probability $r/n$. For fixed sufficiently large $r$ in terms of $\epsilon$, binomial tail bounds and a union bound give at least $(1-\epsilon)rn/2$ edges and no cut with more than $(1+\epsilon)rn/4$ edges, with probability tending to one. Indeed each cut is dominated by a binomial variable with $\lfloor n^2/4\rfloor$ trials, and $2^n\exp(-\epsilon^2 rn/13)$ tends to zero. The expected number of cycles shorter than $g_0$ is at most $\sum_{j=3}^{g_0-1} r^j/(2j)$. Delete one edge per short cycle, losing $o(n)$ edges, and give the remaining edges equal weights of sum one. Choosing $n$ large enough at each $L$ gives the claimed graphs.

Fix $0<\beta<\sqrt{1-\gamma_h}$ and put
\[
 t=\frac{\beta}{2L},\qquad D=1-t^2,\qquad R=\frac{D+\beta t}{2},
 \qquad \Lambda=\frac{2R^2}{D}.
\]
Give the anchors mutual distance $D$ and distance $R$ from each middle label. For middle labels at graph distance $\ell_{ij}$ define, with $\alpha>0$ tending to zero,
\begin{equation}\label{eq:kernel}
 K_{ij}=(-1)^{\ell_{ij}}(1+\ell_{ij})^{-\alpha},\qquad
 \rho_{ij}=\Lambda\sqrt{\frac{1-K_{ij}}{1+2^{-\alpha}}}.
\end{equation}
Use $K_{ij}=0$ between components. The largest middle distance is $\Lambda$, attained on every middle edge.

\para{Local Euclidean distances.}
For fixed $\alpha$ and any fixed number of distinct middle labels, their block of $K$ is positive definite once the girth is sufficiently large. If this failed, take a sequence of counterexamples of increasing girth and pass to a subsequence on which all marked distances converge in $\mathbb N\cup\{\infty\}$. Inside each class of finite limiting distances, the shortest paths between marks have bounded total length. They eventually form a tree, whose marked type can be fixed along a further subsequence. The limiting matrix is block diagonal. Each tree block is a positive mixture of kernels $(-e^{-s})^\ell$ with density $s^{\alpha-1}e^{-s}/\Gamma(\alpha)$ on $s>0$, by the gamma integral. For each $s$ a fair root sign, multiplied along edges by independent signs of mean $-e^{-s}$, gives this covariance. Every pattern of signs at distinct marks has positive probability, proving strict positive definiteness. This contradicts the assumed failure.

Choose girth large enough for all blocks of size at most $\max(4,L)$, and also larger than $4\exp(1/\alpha^2)$. On middle quadruples \eqref{eq:kernel} now gives scaled Euclidean chord distances. Triangles involving anchors hold since $D\le2R$ and $\Lambda\le D$ for large $L$. With one anchor Ptolemy reduces to a middle triangle inequality, and with both it follows from $D\Lambda=2R^2$.

\para{The middle mass bound.}
For all laws $\nu$ on at most $h$ middle labels we claim, uniformly,
\begin{equation}\label{eq:midmass}
                  \nu^\top\rho\nu\le \Lambda(\gamma_h+o(1)).
\end{equation}
For $h=\infty$, test $K$ on $L$ independent samples of law $\nu$, allowing repetitions. The expected sum of the entries is $L+L(L-1)\nu^\top K\nu\ge0$. Cauchy--Schwarz in \eqref{eq:kernel} gives the assertion.

For fixed finite $h$, pass to a subsequence on which the masses, kernel magnitudes and signs on the support converge, keeping the support size fixed. The limiting magnitudes $c_{ij}$ are ultrametric similarities, since
\[
 (1+\ell_{ij})^{-\alpha}\ge 2^{-\alpha}
  \min\{(1+\ell_{il})^{-\alpha},(1+\ell_{lj})^{-\alpha}\}.
\]
Inside any class with positive limiting similarities all distances are eventually below $\exp(1/\alpha^2)$. The shortest paths for each triple contain no cycle. Thus each triple has even total distance and the limiting signs are $\sigma_i\sigma_j$ for some signs $\sigma_i$. Apply Theorem~\ref{thm:energy} in Appendix~\ref{sec:energy} to get \eqref{eq:midmass} along this subsequence. This gives the uniform claim, since a sequence violating it would also have such a subsequence.

\para{Checking the budget.}
For finite $k$ a support with at most one anchor has diameter at most $1/2+o(1)$, so the test is at most $(1+o(1))(1-1/k)<1$ eventually. In all other cases \eqref{eq:midmass} applies to the middle part. For fixed total middle mass $z$ split the remaining mass equally between anchors to maximize the test. The resulting value is bounded by
\[
 D(1-z)^2+4Rz(1-z)+2z^2\Lambda(\gamma_h+o(1))
 = D+2\beta tz-\bigl[D+2\beta t-2\Lambda(\gamma_h+o(1))\bigr]z^2 .
\]
The bracket tends to $1-\gamma_h>\beta^2$, so this is at most 1. The score and cut weight are
\[
 LD+\Lambda=L+\tfrac12+\frac{\beta^2}{4L}+O(L^{-2}),
 \qquad M=L+\tfrac12+o(L^{-1}).
\]
Since $b=1/2+o(L^{-1})$, letting $\beta$ increase to $\sqrt{1-\gamma_h}$ proves sharpness. The girth and cut requirements were independent of $k,\beta$. On this same graph sequence the liminf for the optimum is thus at least $\beta^2$ for every fixed admissible $\beta$. This proves Theorem~\ref{thm:support}.

One sees the missing curvature already on one middle edge together with both anchors. In a CAT$(0)$ space its endpoints would both lie within $\sqrt{R^2-D^2/4}$ of the anchor midpoint, whereas their prescribed mutual distance tends to $1/2$.

\appendix
\section{The sharp bound above ninety-five percent}
\label{sec:cat95}

A comparison along one diameter gives the sharp coefficient well beyond
the limiting regime. The same random cut works for every pair of sites.
We give an exact certificate for the two scalar variables remaining after
the geometric reduction.

\begin{thm}\label{thm:cat95}
Let a finite loopless graph have nonnegative edge weights $w_{ij}$,
total weight $W>0$, maximum cut weight $M\ge 19W/20$, and $b=W-M$.
Let $\rho$ be a table of distances between its labels in a CAT$(0)$ space.
Coincident sites are allowed. For every probability vector $\mu$
supported on at most four labels assume
\begin{equation}\label{eq:cat95mass}
  2\mu^\top\rho\mu\le 1 .
\end{equation}
Then
\begin{equation}\label{eq:cat95graph}
  P:=\sum_{i<j}w_{ij}\rho_{ij}\le M+\frac{b^2}{4(M-b)}.
\end{equation}
If $b>0$, equality is attainable precisely when the nonisolated labels
admit a partition into three classes with all positive edges between classes
and total weights $W-2b,b,b$ on the three class pairs.
Every attaining table on these labels is constant within each class of
such a partition. Its three distances, in the same order as the weights, are
\[
     1-t^2,\quad (1+t)/2,\quad (1+t)/2,\qquad t=\frac{b}{2(M-b)}.
\]
\end{thm}

\subsection{The cut estimate and its application}

Write $D$ for the diameter of $\rho$. Testing two equal masses shows
$D\le 1$. If $D>0$ put $D=1-t^2$, $d=\rho/D$, and choose diameter
endpoints $o,o'$. We use the coordinates
\begin{equation}\label{eq:cat95coords}
 d(o,i)=x_i+s_i,\qquad d(o',i)=1-x_i+s_i,\qquad
 r_i=\min(x_i,1-x_i).
\end{equation}
Thus $0\le s_i\le r_i$ by the triangle inequality and the choice of diameter.

\begin{lem}\label{lem:cat95cut}
Assume \eqref{eq:cat95mass}. For either of the following choices of $\tau$,
there is a random cut with independent bits and pairwise separation
probabilities $V_{ij}$ satisfying
\begin{equation}\label{eq:cat95cut}
 d_{ij}\le \tau+(1-\tau)V_{ij}\qquad\text{for all }i,j.
\end{equation}
The choices are
\begin{equation}\label{eq:cat95scale}
 \begin{array}{lll}
 \text{I} & \tau=t/(1-t), & 0\le t\le 1/22,\\
 \text{II}& \tau=(19t^2+1/72)/(1-t^2), & 1/36\le t\le 1/5.
 \end{array}
\end{equation}
For $t>0$, a tight pair has either opposite deterministic bits and distance
$1$ in $d$, or one chosen endpoint and a site equidistant from both
endpoints at $(1+t)/2$ in $\rho$. The latter requires $\tau=t/(1-t)$.
If such a pair occurs, all tight pairs use only the two chosen sites
and a single third site, up to coincidences.
\end{lem}

Two elementary estimates will be useful for both proofs. Put
$b_0=t^2/D$ and $m_*=t/[2(1-t)]$. Test the masses
$1/2-(1-x_i)z,1/2-x_i z,z$ on $o,o',i$, for $0\le z\le1/2$.
The excess of $2\mu^\top d\mu$ above $1$ is
$4s_i z-4(s_i+x_i(1-x_i))z^2$. Maximizing this quadratic gives
\begin{equation}\label{eq:cat95triple}
 s_i^2\le b_0(s_i+x_i(1-x_i)),\qquad s_i\le m_*.
\end{equation}
Indeed the maximizing $z$ is in the indicated interval when the
quadratic is nonzero, and $x_i(1-x_i)\le1/4$.
Ptolemy with $o,o'$ gives
\begin{equation}\label{eq:cat95ptol}
 d_{ij}\le x_i+x_j-2x_ix_j+s_i+s_j+2s_i s_j .
\end{equation}
This also follows by Euclidean Ptolemy in the two comparison triangles
used below.

\begin{proof}[Proof of Theorem~\ref{thm:cat95} from Lemma~\ref{lem:cat95cut}]
We may take $b>0$ and $P\ge M$, so that $t^2\le b/W\le1/20$.
In range I, summing \eqref{eq:cat95cut} gives
\[
 P\le DM+t(1+t)b=M+bt-(M-b)t^2 .
\]
In range II the corresponding upper bound is
$M+b/72-(M-19b)t^2$. This implies \eqref{eq:cat95graph} since
$t^2\ge1/1296\ge b/[72(M-b)]$ and $M-19b\ge0$.

We exclude $1/5\le t\le1/4$ by a coarser cut.
Put $c=m_*(1+2m_*)/(1-2m_*)\le 1/3$, $c_i=\min(c,r_i)$, and
switch each bit independently from the nearer endpoint with probability
$(r_i-c_i)/(1-2c_i)$. Write $V$ for its separation probabilities.
If $c_j=c$, set $B=s_i+s_j+2s_i s_j$ and $C=c_i+c_j-2c_i c_j$.
Substitution in \eqref{eq:cat95ptol} yields
\[
 d_{ij}-V_{ij}\le(B+C)(1-V_{ij})+(B-C)V_{ij}.
\]
Here $C-B\ge c-m_*-2m_*(c+m_*)=0$, since $c_i\ge s_i$ and $s_i,s_j\le m_*$.
Also $B+C\le2(m_*+c)$ since $C\le 2c-2c^2$.
If both $c_i,c_j<c$, the bits are deterministic, so the triangle and
diameter bounds give the same estimate
$d_{ij}\le V_{ij}+2(m_*+c)(1-V_{ij})$.
Since $2(m_*+c)=2t/(1-2t)\le1$, summation and $P\ge M$ would force
\[
 \frac Wb\le1+\frac{2(1-t^2)}{t(1-2t)}
 \le 1+\frac{2}{(1/5)(1-2/5)}<20.
\]

For $b>0$ equality in \eqref{eq:cat95graph} requires $t>0$, since at $t=0$ the bound in range I is $M$. Every positive edge must be tight and every cut of positive
probability must be optimal. The positive edges cannot all join opposite
deterministic bits, since $b>0$. Thus the second type of tight pair in
the lemma occurs, and the whole nonisolated table uses the three sites.
In range II the identity
$19t^2+1/72-t(1+t)=18(t-1/36)^2$ then forces $t=1/36$.
In either range the quadratic upper bound from range I must be sharp,
so $t=b/[2(M-b)]$. The cut in the proof below gives each label at the
third site a fair bit. Assigning all of them to either side yields two
optimal cuts. It follows that the two totals incident with that class
are both $b$. No positive edge can join coincident sites.

Conversely the stated triangle exists in the Euclidean plane.
For total mass $z$ at the third site, splitting the rest equally between
the endpoints maximizes $2\mu^\top\rho\mu$ and gives
$1-(t-(1+t)z)^2$. The three class weights give precisely
\eqref{eq:cat95graph} with equality.
\end{proof}

\subsection{Comparing the two orientations}

We prove Lemma~\ref{lem:cat95cut}. At $t=0$, all $s_i=0$ and the independent
Bernoulli bits with parameters $x_i$ suffice by \eqref{eq:cat95ptol}.
For $t>0$ set
\[
 m=\tau/2,\qquad \theta=b_0/m,\qquad \chi=m_*/m .
\]
We have $m_*\le m<1/2$ by \eqref{eq:cat95scale}.
Start each bit on the nearer side, breaking ties arbitrarily, and
switch independently with probability
\[
                       v_i=\frac{(r_i-m)_+}{1-2m}.
\]
Call a label clipped if $r_i\le m$.

The Euclidean comparison triangle on the unit base $oo'$ has third
vertex $(X_i,Y_i)$, where
\[
 X_i=x_i+(2x_i-1)s_i,\qquad
 Y_i=2\sqrt{x_i(1-x_i)s_i(1+s_i)}.
\]
Both $X_i$ and $X_j$ lie in $[0,1]$, so the line segment joining
$(X_i,Y_i)$ to $(X_j,-Y_j)$ meets the base. Comparison to that point
on the two sides followed by the triangle inequality gives
\begin{equation}\label{eq:cat95triangles}
          d_{ij}^2\le (X_i-X_j)^2+(Y_i+Y_j)^2 .
\end{equation}

For a pair of clipped labels on opposite sides, use the diameter bound.
For a pair on the same side, orient the endpoints so both $x_i,x_j\le1/2$.
For opposite sides with exactly one clipped, put the clipped label on the
side of $o$. In these two cases the target in \eqref{eq:cat95cut} is
\begin{equation}\label{eq:cat95target}
 T=\xi_i+\xi_j-\frac{2(\xi_i-m)(\xi_j-m)}{1-2m},
 \qquad \xi_i=\max(x_i,m),\qquad \xi_j=\max(x_j,m).
\end{equation}
In the second case one factor of the product vanishes.

For opposite sides with neither label clipped, reflect one comparison
triangle by replacing its $x$ with $1-x$. Compute $T$ and the upper
comparison length $C$ from \eqref{eq:cat95target} and
\eqref{eq:cat95triangles} in these new coordinates.
Write $T',C'$ for the true target and the original comparison length.
With $L=(1-2x_i)(1-2x_j)\ge0$ in the new coordinates, direct subtraction gives
\begin{align*}
 (C')^2-C^2&=L(1+2s_i)(1+2s_j),\\
 T'-T&=L/(1-2m),\qquad
 (T')^2-T^2=L(1+2m)/(1-2m).
\end{align*}
Since $(1+2m)^2\le(1+2m)/(1-2m)$, a tight or violating pair still
satisfies $C\ge T$. The mass tests below use the true distances.
We never assume there is a realized table after reflection.

Reorder so that $p=x_i+s_i\le p'=x_j+s_j$. In all cases
$T\ge\max(2m,x_i+m,x_j+m)$. If $p=0$, label $i$ coincides with $o$
and equality requires $s_j=m$. By \eqref{eq:cat95triple} this forces
$m=m_*$ and $x_j=1/2$. Henceforth suppose $p>0$ and that the pair is
tight or violating. Define
\[
 q=p/p',\qquad h=(T-p')/p,\qquad k=s_i/p,\qquad \ell=s_j/p',
 \qquad A=m/p'.
\]
Here $0<q\le1$, $0\le h\le1$ since $T\le C\le p+p'$, and
$0\le k,\ell\le1/2$. The target and \eqref{eq:cat95triple} imply
\begin{align}
 A&\le\min\{(1+qh)/2,\ \ell+qh,\ qk+1-q+qh\},\label{eq:cat95A}\\
 qk^2&\le\theta A,\quad \ell^2\le\theta A,\quad qk,\ell\le\chi A,\quad
 \ell\le\frac{\theta+\sqrt{\theta^2+4\theta qh}}2 .\label{eq:cat95kle}
\end{align}
The last bound uses $\ell^2\le\theta(\ell+qh)$.

\subsection{Two transfers and two mass tests}

We first show, with $h'=1-q+qh$,
\begin{equation}\label{eq:cat95transfer}
 k\le 2\sqrt{th}-th,\qquad
 \ell\le 2\sqrt{t h'}-t h'.
\end{equation}
Put $\eta=(m-s_j)/p\in[0,h]$. Use masses
$c,c,z$ on the two endpoints and $j$, with
$c=1/[2(1+t)]$, $z=t/(1+t)$. The slack in
$2\mu^\top d\mu\le1/D$ is $4z(1-z)(m_*-s_j)\le4z(1-z)\eta p$.
Transfer $0<\lambda\le c$ from the endpoint at distance $p$ from $i$
to label $i$. Without reflection, $d_{ij}$ exceeds the distance from
that endpoint to $j$ by at least $hp$. With reflection that distance
is $1-x_j+s_j$, and the target satisfies
\[
       T'-(1-x_j+s_j)=2(m-s_j)-(T-p').
\]
Thus in both cases the excess is at least $p(2\eta-h)$.
Dividing the change in the mass test by $4\lambda p$ gives
\[
      2ck-\lambda+z(2\eta-h)\le z(1-z)\eta/\lambda .
\]
Take $\lambda=\sqrt{z(1-z)\eta}\le c$, passing to a limit if $\eta=0$.
Then $k\le2\sqrt{t\eta}-2t\eta+th\le2\sqrt{th}-th$ since $t\eta\le1/4$.
Exchanging $i,j$ gives the second inequality.

Next let a bar denote the average on $i,j$ with weights
$\alpha,1-\alpha$. Put masses $z\alpha,z(1-\alpha)$ on $i,j$, and
$1/2-(1-\bar x)z,1/2-\bar xz$ on the endpoints, with $0\le z\le1/2$.
Use the original $x$ values to set the masses. The test reads
\[
 z\bar s-z^2\{\bar s+\bar x(1-\bar x)-\alpha(1-\alpha)d_{ij}\}
 \le b_0/4 .
\]
The braces are at most $\bar p-\bar x^2-\alpha(1-\alpha)T$, where
$\bar p=\alpha p+(1-\alpha)p'$ and we now use the coordinates after
any reflection. Indeed the original $\bar x(1-\bar x)$ then exceeds
the reflected one by $\alpha(1-\alpha)L$, covered by $d_{ij}-T\ge T'-T\ge L$.
If $\bar s\ge b_0$, take $z=b_0/(2\bar s)$ to get
\[
                \bar s^2\le b_0(\bar p-\bar x^2-\alpha(1-\alpha)T).
\]
Otherwise use $\bar s<b_0$ directly. Put $S=k+\ell$, $U=qk+\ell$.
Substituting $\alpha=1/(1+q)$ and $\alpha=1/2$, respectively, yields
\begin{align}
 S&\le\max\left\{\theta A(1+1/q),
 \sqrt{[\theta A(1/q+2-h)-b_0 q(2-k-\ell)^2]_+}\right\},\label{eq:cat95S}\\
 U&\le\max\left\{2\theta A,
 \sqrt{[\theta A(1+q(2-h))-b_0(q(1-k)+1-\ell)^2]_+}\right\}.\label{eq:cat95U}
\end{align}
In \eqref{eq:cat95S} we weakened $-b_0(2-k-\ell)^2$ to
$-b_0 q(2-k-\ell)^2$ using $q\le1$.

\subsection{The angle bound and the rational certificate}

The two comparison angles at the left endpoint are
\[
      2\arcsin\sqrt{(1-x_i)k}
       \qquad\text{and}\qquad 2\arcsin\sqrt{(1-x_j)\ell}.
\]
For example
$(p-X_i)/(2p)=(1-x_i)k$. Put $F=(1-x_i)k+(1-x_j)\ell$.
Since $u\mapsto\arcsin\sqrt u$ is concave on $[0,1/2]$, the cosine
of the angle sum is at least $\cos(4\arcsin\sqrt{F/2})=2(1-F)^2-1$.
But $C\ge T=p'+hp$ forces this cosine to be at most
$q(1-h^2)/2-h$ by the cosine rule. Hence
\begin{equation}\label{eq:cat95angle}
 F\ge B:=1-\tfrac12\sqrt{(1-h)(2+q(1+h))}.
\end{equation}
Here $x_i=m q(1-k)/A$ and $x_j=m(1-\ell)/A$.

One more constraint is useful. Write $g=q(1-h)-U=(x_i+x_j-T)/p'$.
If $g>0$ then neither label is clipped, so $A<q$ and
\begin{equation}\label{eq:cat95quadratic}
 \frac{1-\tau}{\tau} g A
   =(q(1-k)-A)(1-\ell-A)\le(q-A)(1-A).
\end{equation}
Consequently $A$ is bounded above by the smaller root of the last
quadratic with equality. That root increases with $q,\tau$ and decreases
with $g$, by inspection on $0<A<q\le1$.

The accompanying \texttt{check-envelope.py} excludes these necessary
conditions using only integers and rational arithmetic. We detail the check
to make the certificate reproducible. Start on the full closed unit square
in $q,h$. The $t$ intervals have the following consecutive endpoints,
listed by their reciprocals. Here $\infty$ denotes the endpoint zero.
\[
\begin{array}{ll}
 \mathrm{I} & \infty,28,25,24,23,22,\\
 \mathrm{II}& 36,25,20,17,16,15,14,13,12,11,10,9,8,6,5 .
\end{array}
\]
Use the right endpoint for upper bounds on $t,\tau,\theta$ and the
left endpoint for lower bounds on $m,b_0$. Use $\chi=1$ in I and its
upper bound at the left endpoint in II, since
$t(1+t)/(19t^2+1/72)$ decreases for $t\ge1/36$.

On each box the check takes the lower bound on $B$ from the largest
$q$ and smallest $h$. It starts with
$A\le(1+qh)/2$ and, for $\chi<1$, $A\le qh/(1-\chi)$.
It bounds $k,\ell$ by $1/2$, \eqref{eq:cat95transfer} and the last
bound of \eqref{eq:cat95kle}. The following steps are repeated at most
ten times per box.
\begin{enumerate}
\item Use $A\le\ell+qh$ and \eqref{eq:cat95kle} to reduce the upper
bounds on $A,k,\ell$. Compute lower bounds on $x_i,x_j$ from
\eqref{eq:cat95angle}. Reject the box if either exceeds $1$ or if
the resulting upper bound on $F$ is below $B$. Otherwise use
$S\ge B/(1-\min(x_i,x_j))$.
\item Bound $S,U$ above by \eqref{eq:cat95S} and \eqref{eq:cat95U},
using also $qS\le U\le S$. Reject inconsistent bounds. If the box
has $q<1$ throughout, bound $\ell$ above by $(U-qS)/(1-q)$.
\item Reduce the upper bound on $A$ via
$2A\le1+q(2h-1)+U$, by adding two bounds in \eqref{eq:cat95A}.
If the lower bound on $g$ is positive, also use
\eqref{eq:cat95quadratic} in the form
\[
 A\le\frac{2q}{X+\sqrt{X^2-4q}},\qquad X=1+q+(1-\tau)g/\tau .
\]
\end{enumerate}
Rejecting $A\le0$ is valid since $t>0$. Boxes touching $q=0$ omit
bounds dividing by $q$. Each upper square root is
$(1+\lfloor\sqrt{10^{12}u}\rfloor)/10^6$ for radicand $u$, evaluated by
integer square root after flooring $10^{12}u$. Subtracting $10^{-6}$
gives the lower square root in the denominator above.
If the test has not excluded a box, divide both intervals in half and
repeat on all four closed children. The program raises an error on an
unresolved box at depth 16. Running \texttt{python3 check-envelope.py}
excludes all cases in $6{,}667$ boxes of maximum depth 12.

\subsection{Tight pairs}

The exclusions were for weak inequalities $C\ge T$ and $d_{ij}$ at least
the actual target, so they rule out equality as well as violation when
$p>0$. The only possibilities left are opposite clipped labels at diameter
and the anchor case with $s_j=m=m_*$ and $x_j=1/2$.
All such third sites coincide. Indeed the symmetric test with masses
$c,c,z$ in the transfer argument is then tight, and splitting its positive
third mass between two distinct such sites would strictly increase its value.

If this third site exists, transfer a mass $\lambda$ from the nearer
endpoint to any label $i$ in that tight test. The triangle inequality
gives a lower bound $-(r_i+s_i)$ for the change of its distance to
the third site relative to the endpoint. Dividing by $4\lambda$ and
letting $\lambda$ decrease to zero gives
$(2c-z)s_i\le z r_i$, or $s_i\le\tau r_i$.
For an opposite clipped pair \eqref{eq:cat95ptol} now bounds the distance by
\[
 1-r_i-r_j+2r_ir_j+s_i+s_j+2s_i s_j
 \le 1-\bigl(1-\tau-(1+\tau^2)m\bigr)(r_i+r_j).
\]
The coefficient in parentheses is positive since here $m=m_*$ and
$t\le1/22$. Thus tight diameter pairs use only the two chosen sites.
This proves Lemma~\ref{lem:cat95cut}.

\section{Energy of signed ultrametric similarities}\label{sec:energy}

The finite support sizes in Theorem~\ref{thm:support} require a parity correction. We give its exact form and all equality cases. The inequality is also used in \cite{LongEdges}. We include the square completion and the equality analysis here for completeness.

\begin{thm}\label{thm:energy}
Let $h\ge1$ be an integer and let $c_{ij}=c_{ji}\in[0,1]$, $c_{ii}=1$, satisfy $c_{ij}\ge\min(c_{il},c_{lj})$ for all $i,j,l$. Choose $\sigma_i\in\{-1,1\}$ and put $K_{ij}=\sigma_i\sigma_j c_{ij}$. For every probability vector $\mu$ on these $h$ labels,
\[
 \sum_{i,j}\mu_i\mu_j\sqrt{1-K_{ij}}\le1-\frac1{T_h},
 \qquad T_h=\frac{2\lfloor h/2\rfloor}{2-\sqrt2}+(h\bmod2).
\]
Equality holds exactly for disjoint opposite-sign pairs with similarity one, one additional singleton if $h$ is odd, and all similarities between blocks zero. Each paired label has mass $1/[(2-\sqrt2)T_h]$ and the singleton has mass $1/T_h$.
\end{thm}

\begin{proof}
Put $a=\sqrt2-1$, $d=1-a$ and
\[
 A(c)=1-\sqrt{1-c},\qquad B(c)=\sqrt{1+c}-1,\qquad
 \delta(c)=A(c)-B(c)=\tfrac12(A(c)^2+B(c)^2).
\]
Let $M_{ij}=1-\sqrt{1-K_{ij}}$. Then
\[
 M=dI+G+H,\quad G_{ij}=\sigma_i\sigma_j B(c_{ij}),\quad
 H_{ij}=\delta(c_{ij})\one_{\{i\ne j,\ \sigma_i=\sigma_j\}} .
\]
The matrix $G$ is positive semidefinite. Indeed the relations $c_{ij}\ge s$ for $0<s\le1$ are nested equivalence relations, and $G$ integrates the signed block matrices against $dB(s)$. Also $H$ is entrywise nonnegative. Hence $\mu^\top M\mu\ge d/h$, proving the even bound.

\para{The odd correction.}
For odd $h$ choose a sign in strict majority. Descend the nested partitions, retaining at each refinement a child with a strict majority of this sign, then choose an index $i$ of that sign in the final class. After removing $i$ its sign has at least as many representatives as the other sign in its class at every threshold. Integrating over the threshold gives $\sum_{j\ne i}K_{ij}\ge0$.

Put $R=[h]\setminus\{i\}$, $u=M_{Ri}$, $x=\mu_i$, $v=\mu_R$ and $\lambda=1/T_h$. The choice of column gives
\[
           \|\one-u\|^2=\sum_{j\ne i}(1-K_{ij})\le h-1 .
\]
Let $t=\min(x/\lambda,1)$, $z=x-t\lambda$ and $w=\one-tu$. By convexity $\|w\|^2\le h-1$. We separate $x=t\lambda+z$ in the cross term, retaining the first portion exactly and using $G$ for the second. With $i$ listed first, completing the square gives the identity
\begin{align*}
 \mu^\top M\mu-\lambda
  &=(x-\lambda)^2-z^2 + d z^2+(z,v)^\top G(z,v)
      +2z H_{iR}v+v^\top H_{RR}v\\
  &\qquad +d\|v-\lambda w/d\|^2
      +\frac{\lambda^2}{d}(h-1-\|w\|^2).
\end{align*}
In the expansion use $x+\one^\top v=1$ and $\lambda^2(1+(h-1)/d)=\lambda$. Each term is nonnegative, grouping the first two since $z=(x-\lambda)_+$. Equality requires $z=0$, $x=\lambda$, $v=\lambda(\one-u)/d$, and zero forms for $G_{RR}$ and $H_{RR}$ on $v$.

\para{Rigidity.}
On any set of positive weights with zero forms for both $G$ and $H$, there is no positive similarity between distinct labels of the same sign. The signed sum of weights on every class near level one must vanish by the integral representation of $G$. Thus the set consists of opposite pairs at similarity one with equal weights in each. Cross similarities vanish because the two labels in a pair have identical similarities to any other label.

In the even case equality requires uniform masses and these two zero forms. In the odd case all masses must be positive. A zero entry would allow the stronger bound $d/(h-1)>\lambda$ on the remaining labels if $h>1$. Thus $R$ consists of opposite pairs. Within each pair the two masses are $\lambda\sqrt{1-c}/d,\lambda\sqrt{1+c}/d$ for the common similarity $c$ to $i$. They are equal only if $c=0$. Hence $v=\lambda\one/d$, including the empty case. Substitution verifies attainment in both parities.
\end{proof}

\section{The exact cost of the four-label test}\label{sec:fourmass}

Theorem~\ref{thm:main} uses four-label tests. In the absence of a gap the same tests have a strictly positive limiting cost. We compute this cost by a pair of matching constructions for the variational problem of Section~\ref{sec:books}. The random approximation in the upper bound identifies the distribution function used for the lower bound.

\begin{thm}\label{thm:fourmass}
Let $w$ be the solution in $(0.098,0.099)$ of
\[
        2T-1=2w(T+U),\qquad T=e^{2w},\quad U=e^{2(1-w)} .
\]
Write $E=TU=e^2$ and $R=U^2-T^2-2-4E(1-2w)$. Then
\[
              \Delta_2=\frac1{2R+4(T+U)}=0.02068705\ldots .
\]
\end{thm}

\para{From jumps to three levels.}
Put $c=1/(2R+4(T+U))$ and $p=cR=\tfrac12-2c(T+U)$. Let $F$ be the distribution function of a law on $(0,1)$. By \eqref{eq:variance}, the condition \eqref{eq:step} for $h=2$ says
\begin{equation}\label{eq:levels}
      \int_0^1(F-S)^2\,dx\ \ge\ c\bigl(2(D-A)-1\bigr)
\end{equation}
for every nondecreasing step function $S$ with three consecutive levels $A,B,D$ and jumps in the support of the law. Levels may coincide. The freedom to add a constant to all three levels is essential here.

\subsection{The random approximation}

Use a uniform parameter $v\in[0,1]$. Define three functions $a,b,d$ by
\begin{align*}
 b(v)&=
 \begin{cases}
   p+4ce^{2v},&0\le v\le w,\\
   \frac12+2c(e^{2v}-e^{2(1-v)}),&w\le v\le1-w,\\
   1-p-4ce^{2(1-v)},&1-w\le v\le1,
 \end{cases}\\
 a(v)&=
 \begin{cases}
   p-2(p+2c)e^{-2v},&0\le v\le w,\\
   \frac12-2ce^{-2v}\bigl(R+2+T^2+E+4E(v-w)\bigr),&w\le v\le1-w,\\
   p,&1-w\le v\le1 ,
 \end{cases}
 \qquad d(v)=1-a(1-v).
\end{align*}
Thus $b(v)=1-b(1-v)$. Write $y=(a+b)/2$, $l=b-a$ and $q=y(1-w)=\tfrac12-2cT$. The choice of levels satisfies the following identities.
\begin{equation}\label{eq:calibration}
 \begin{gathered}
 y(0)=0,\quad y'=l>0\quad(0<v<1-w),\qquad
 0<y'<l\quad(1-w<v<1),\\
               \int_0^1a(v)\,dv=0,\qquad \int_0^1a(v)^2\,dv=c .
 \end{gathered}
\end{equation}

Here and below derivative formulas are understood off the break points. To check the ranges, the difference $2(1-w)e^{2w}-2we^{2(1-w)}-1$ has derivative $2(1-2w)(T-U)<0$. Its signs at $0.098529690$ and $0.098529691$ are respectively positive and negative. These bounds, $9<R<10$ and $0.02068705<c<0.02068706$ follow for example by summing the exponential series through degree 20 and bounding the remaining terms by twice the first omitted term for arguments in $[0,2]$. The formulas for $p,R$ give continuity at both joins. On $[0,1-w]$, $a$ increases strictly since $R+2+T^2>E$, and $b>a$ since $a\le p<b$. Differentiate the formulas to get $y'=l$ there. On the last interval $y'=4ce^{2(1-v)}<1-2p-4ce^{2(1-v)}=l$. Reflection gives $d>b$.

For the integrals, use $b-a=y'$ and $b^2-a^2=(y^2)'$ up to $1-w$. The first gives
\[
     \int_0^1 a=\tfrac12-q-w(1-2p)+2c(T-1)
               =2c[2T-1-2w(T+U)]=0.
\]
The second gives
\begin{align*}
 \int_0^1 a^2
 &=wp^2-q^2+\int_0^{1-w} b^2\\
 &=2w(p^2-1/4)+4cp(T-1)+2cT+2c^2R\\
 &=c+2c(p+1/2)[2T-1-2w(T+U)]=c .
\end{align*}

For $u\in[0,1]$, approximate $u$ by the nearest of $a(v),b(v),d(v)$ and denote the expected squared error by $J(u)$. We claim
\begin{equation}\label{eq:flatcost}
             J(u)\le c,\qquad J(u)=c\text{ on }[0,q]\cup[1-q,1].
\end{equation}
By symmetry take $u\le1/2$. The two thresholds are $y(v)$ and $1-y(1-v)$, the latter always above $1/2$. Differentiating the minimum away from ties, which have zero probability at fixed $u$, gives
\[
   \tfrac12 J'(u)=u-\int_{\{v:\,y(v)<u\}}l(v)\,dv .
\]
By \eqref{eq:calibration} this vanishes up to $q$ and is nonpositive from $q$ to $y(1)$. Beyond that point it equals $u-1/2$. Now use $J(0)=c$.

For a finitely supported law, taking the nearest levels to $F(x)$ gives a nondecreasing step function with jumps only at support points. Its first and last levels are $a,d$, respectively, for almost every $v$. The average span is $\int(d-a)=1$. Hence if \eqref{eq:levels} holds with any constant $c'$ in place of $c$, averaging and using \eqref{eq:flatcost} gives $c'\le c$. This proves $\Delta_2\le c$.

\subsection{A distribution for which the approximation is optimal}

On $[0,1-w]$ put
\[
                X(v)=\frac{2ce^{2v}}{l(v)} .
\]
It increases from $x_0=c/(p+4c)$ to $1/2$. Indeed $l(1-w)=4cU$ and $X'/X=2a'/l$ by $y'=l$. Extend $X$ by $1/2$ for $v\ge1-w$, and write $Y(v)=1-X(1-v)$.

Define the increasing distribution function $F$ on the left half of the interval by
\[
 F(x)=0\quad(0\le x\le x_0),\qquad
 F(X(v))=y(v)\quad(0\le v<1-w).
\]
Reflect by $F(x)=1-F(1-x)$ on the right half and take the right-continuous value at $1/2$. Thus $F$ jumps from $q$ to $1-q$ at $1/2$. This is the interval of values on which the error in \eqref{eq:flatcost} can be smaller than $c$.

Fix two jump positions $x_0\le x\le z\le 1-x_0$ and minimize
\[
        \int_0^1 (F-S)^2-c\bigl(2(D-A)-1\bigr)
\]
over the three levels. Put $G(x)=\int_0^x F$. The minimizing levels are
\begin{equation}\label{eq:centers}
 A(x)=\frac{G(x)-c}{x},\qquad
 B(x,z)=\frac{G(z)-G(x)}{z-x},\qquad
 D(z)=1-A(1-z).
\end{equation}
They are ordered by monotonicity of $F$. When $x=z$, the middle level is immaterial. Denote this continuous minimum by $J_0(x,z)$.

\para{A family of stationary pairs.}
For $x=X(v)$, $z=Y(v)$ the levels in \eqref{eq:centers} are exactly $a(v),b(v),d(v)$. Indeed,
\[
           G(X(v))=a(v)X(v)+c
\]
at $v=0$, and differentiation preserves the identity since $X'l=2Xa'$ up to $1-w$. Both sides are constant afterwards. Reflection gives the last level. For the middle one use
\[
  b-X(b-a)+(1-Y)(d-b)=1/2.
\]
On the central parameter interval this follows by cancellation of the two exponentials. On $0\le v\le w$ use $Y=1/2$, $d=1-p$, $X(b-a)=2ce^{2v}$ and $b=p+4ce^{2v}$. The last interval follows by symmetry. This proves the claimed identities because $\int_0^1 F=1/2$.

The nearest-level approximation of $F$ has these jump positions. For example, the first threshold $y(v)$ is attained at $X(v)$ when $v<1-w$, and otherwise falls in the jump of $F$ at $1/2$. At differentiability points the boundary derivatives are
\begin{equation}\label{eq:jder}
  \partial_x J_0=(B-A)(2F(x)-A-B),\qquad
  \partial_z J_0=(D-B)(2F(z)-B-D).
\end{equation}
Thus $J_0(X(v),Y(v))$ is constant. Each moving boundary is at the midpoint of its two levels, and a stationary boundary makes no contribution. Continuity covers the joins. The constant is zero by averaging over $v$, using \eqref{eq:flatcost}, the range of $F$ and the average span one.

\para{Global optimality.}
For $x<1/2$ let $r(x)=Y(v)$ where $X(v)=x$ and $v<1-w$. This function is continuous and nondecreasing, with $r(x_0)=1/2$. For fixed $x$, the middle mean $B(x,z)$ increases weakly with $z$. At $z=r(x)$ it equals $2F(x)-A(x)$, so \eqref{eq:jder} gives
\[
      \partial_x J_0\le0\quad\text{if }z\ge r(x),\qquad
      \partial_x J_0\ge0\quad\text{if }z\le r(x).
\]
For fixed $z\ge1/2$ the minimum over $x\le1/2$ is therefore at a point of our family. If $z$ exceeds the range of $r$, use $x=1/2$ and $v\in[1-w,1]$. For $x<z<1/2$ one has
\[
              B(x,z)\ge A(z),\qquad D(z)\ge B(z,r(z)).
\]
Indeed the first left side averages a terminal portion of $[0,z]$, while the second includes the entire right tail and a positive correction. Their sum is at least $2F(z)$, so $\partial_z J_0\le0$. Moving $z$ to $1/2$ cannot increase the minimum. Reflection and continuity cover the other positions. Thus $J_0\ge0$ throughout the triangle.

Finally take any $0<c'<c$. Replacing $c$ in the cost by $c'$ makes its minimum strictly positive for every pair of jumps. For span above $1/2$ this follows from the strict improvement in the penalty, and for smaller or equal span it follows because $F$ is not a step function. The minimum is uniformly positive by compactness and continuity, including at $x=z$. Approximate $F$ in $L^2$ by distribution functions of finite laws supported on $[x_0,1-x_0]$. The minimized costs converge uniformly. Indeed the formulas \eqref{eq:centers}, or the corresponding right-tail mean for an asymmetric approximation, keep all minimizing levels uniformly bounded since the two exterior intervals have length at least $x_0$. The approximating laws therefore satisfy \eqref{eq:levels} with $c'$ once sufficiently close. Lemma~\ref{lem:variational} and $c'\uparrow c$ prove $\Delta_2\ge c$ and complete the proof of Theorem~\ref{thm:fourmass}.

\clearpage\section{Scope and verification}\label{sec:verification}

\para{Proofs and computations.}
The sharp leading thresholds, the five-label refinement, the three-block transition and their examples, the finite sharp threshold for isolated cuts, the sharp error order, both support hierarchies and the equality classification in Appendix~\ref{sec:energy} are mathematical arguments in this paper. The theorem on the $95\%$ range uses the exact finite check described in Appendix~\ref{sec:cat95}. No computational search for optimizers enters these proofs.

\para{Formal proofs.}
The accompanying Lean 4 sources provide independent proofs of the following statements.
\begin{itemize}
\item \texttt{Dominant.Graph.maximum} and \texttt{Dominant.Graph.rigidity} prove the second case of Theorem~\ref{thm:four}. Their free-degree parameter $F$ is $2H$ in this paper. The hypothesis \texttt{Four} includes the pseudometric axioms, Ptolemy and the mass test on four possibly repeated labels. The attaining table satisfies \texttt{AllMass}. The formal proof uses deterministic rounding of a quadratic and a different choice of intermediate constants.
\item The six declarations in \texttt{FiveMatch.lean} check scalar inequalities in Lemma~\ref{lem:Z} and Theorem~\ref{thm:fifth}, including the three component cases in the matching argument. They start from the stated bounds on coordinates, heights and distances. The geometric reductions and the matching construction are hand proofs.
\item \texttt{SignedEnergy.energy\_bound} proves the upper bound of Theorem~\ref{thm:energy} for every finite set with the stated similarity inequalities. The sharp examples and the full equivalence for equality are justified here on paper.
\end{itemize}
The formalization does not assume or verify any tensor result. In particular the arguments at thresholds \eqref{eq:threshold}, \eqref{eq:mass-threshold} and \eqref{eq:fifth} are not fully formalized. The separate rational computation for Theorem~\ref{thm:cat95} is in Python. The verification guide gives dependency versions and commands. Additional regression tests check the endpoint arithmetic of the main estimates, the numerical enclosure in Appendix~\ref{sec:fourmass} and the finite examples. For Proposition~\ref{prp:next} they include rational enclosures at $n=10^8,10^{10}$ and enumeration of all $243$ labeled three-block assignments at each size.

\para{Finite regressions.}
The transition check enumerates cuts, free sets and three-block
partitions up to color permutation for $95{,}543$ nonbipartite weightings
on four and five vertices. It checks \eqref{eq:envelope3}, strict loss
for suboptimal mergers, and the classification when \eqref{eq:threeboundary}
holds and $H>0$. It also tests $8{,}091$ four-vertex books, including
rational perturbations of the boundary. A separate check enumerates
integral pairings on subgraphs of $K_{2,2}$ with capacities in
$\{0,1,2\}$ and one outside label. It checks the independent-set bound,
marginals, height coefficients and three-label support limit.
These finite tests do not establish the general inequalities.

\para{External assumptions.}
Every assertion about $\Gamma_K$ uses the inputs stated in Section~\ref{sec:intro}. The geometric results do not require the tensor inputs. We use the
metric part of \cite[Theorem 4]{Wang} for the tree bound and
\cite[Corollary 6(i) and Theorem 8]{Wang} for four- and five-vertex
equalities involving $B_\infty$.
None of these results is needed for the proofs of
Theorems~\ref{thm:main}, \ref{thm:fifth} and \ref{thm:threeboundary}.

\clearpage\pdfbookmark[1]{References}{references}

\end{document}